\documentclass[12pt,a4paper,reqno]{amsart}
\usepackage[a4paper,top=2.6cm,bottom=2.6cm,left=3.35cm,right=3.35cm,heightrounded]{geometry}
\usepackage{amsmath,amssymb}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Finite-cover extension for collision topoi and a tail-free Belair-Elkies obstruction},
 pdfauthor={Lucas Duchet-Annez},pdfsubject={Arithmetic geometry and model theory. Research preprint}}
\makeatletter
\def\@settitle{\begin{center}\baselineskip14pt\bfseries
 \uppercasenonmath\@title\@title\end{center}}
\def\@setauthors{\begin{center}\vspace{14pt}\normalsize
 \MakeUppercase{Lucas Duchet-Annez}\end{center}}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{question}[theorem]{Question}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbf Z}
\newcommand{\Q}{\mathbf Q}
\newcommand{\F}{\mathbf F}
\newcommand{\cA}{\mathcal A}
\newcommand{\cE}{\mathcal E}
\newcommand{\cF}{\mathcal F}
\newcommand{\cI}{\mathcal I}
\newcommand{\cK}{\mathcal K}

\newcommand{\cO}{\mathcal O}
\newcommand{\cU}{\mathcal U}
\newcommand{\llbracket}{[\![}
\newcommand{\rrbracket}{]\!]}
\newcommand{\cV}{\mathcal V}
\newcommand{\fm}{\mathfrak m}
\newcommand{\fW}{\mathfrak W}
\newcommand{\sG}{\mathcal G}
\newcommand{\sT}{\mathcal T}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Aut}{Aut}

\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Frob}{Frob}
\DeclareMathOperator{\Conj}{Conj}
\DeclareMathOperator{\FLC}{FLC}
\DeclareMathOperator{\Fin}{Fin}
\DeclareMathOperator{\Mod}{Mod}
\DeclareMathOperator{\Set}{Set}
\DeclareMathOperator{\Extr}{Extr}
\DeclareMathOperator{\Sht}{Sht}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\sh}{sh}
\DeclareMathOperator{\sep}{sep}

\DeclareMathOperator{\et}{\mathrm{\acute et}}
\title[Finite-cover extension and a Belair--Elkies obstruction]{Finite-cover extension for collision topoi\\
and a tail-free Belair--Elkies obstruction}
\author{Lucas Duchet-Annez}
\address{ORCID \href{https://orcid.org/0009-0000-3038-308X}{0009-0000-3038-308X}}
\date{December 2026}
\begin{document}
\begin{abstract}
We state completely, as coherent sequents, the collision theories
$\mathbb T_{\mathrm{BD}}$, $\mathbb T_{\mathrm{BD}}^F$ ($F\subset\Z$ a finite
interval) and $\mathbb T_{\mathrm{BD}}^{\Z}$ whose classifying topoi are the
collision topoi $\sG$, $\sG^F$ and $\sG^{\Z}$. Their axioms are: principal
mark ideals $I_{i,n}$ with regular generators and strictly henselian local
quotients, for two legs $i=1,2$; tail ideals with $K_{i,n+1}=I_{i,n}K_{i,n}$;
exclusivity of the marks of one leg; henselianity along products of marks of
the two legs; and the domain axiom \textup{(V$'$)}
($ab\in I_{i,n}\vdash a\in I_{i,n}\vee b\in I_{i,n}$), optionally with the
torsion-free Horn axioms ($px=0\vdash x=0$ for $p\neq 23$). Homomorphisms of
models carry marks and tails onto generators of the marks and tails:
$h(I^A_{i,n})B=I^B_{i,n}$ and $h(K^A_{i,n})B=K^B_{i,n}$. We prove that every
model is either a strictly henselian local ring containing all marks in its
maximal ideal, or a product of two such rings in which every mark of leg $i$
is proper on the $i$-th factor and a unit on the other. The separated locus
$U_{\sep}$, where every leg-$1$ mark is comaximal with every leg-$2$ mark, is
the open subtopos of the second kind of models, and it equals the locus
$I_{1,n}+I_{2,m}=A$ for any single pair $n,m$ (e.g.\ $I_{1,0}+I_{2,0}=A$
when $0\in F$); the topoi are connected. First, we prove that restriction
of finite locally constant sheaves
$j^*\colon\FLC(\sG^{\Z})\to\FLC(U_{\sep}^{\Z})$, and likewise on $\sG$ and on
every $\sG^F$, is fully faithful (Theorem~1.1), via universal polynomial
models, ultraproducts and a homomorphism-preservation argument, with all
non-standard steps proved in the paper (Deligne completeness and strict
henselization are cited). Second, enriching $\sG^{\Z}$ by a ring
automorphism $\Phi$ yields a disconnected topos $\sG^{\Phi}$, with
$\pi_0(\sG^{\Phi})$ surjecting onto $\Conj(G)\times\Conj(G)$ for every finite
Galois quotient $G$ of $\Pi=\pi_1^{\et}(\Spec\Z[1/23])$, while pullback of
finite locally constant sheaves along $\sG^{\Phi}\to\sG^{\Z}$ is faithful
(Theorem~1.2). Third, we prove a model-theoretic obstruction on
the \emph{tail-free} $\Phi$-topos $\sG^{\Phi,\mathrm{nt}}_N$: using
Elkies's infinitude of supersingular primes, Serre's density-$0$ bound, and
Belair--Macintyre--Scanlon's AKE theorem for $(W(\overline{\F}_p),\varphi_p)$,
no global coherent rank-$2$ $\Phi$-shtuka on $\sG^{\Phi,\mathrm{nt}}_N$
realizes the Dieudonn\'e family $\{M_\triangle(E[p^\infty])\}_{p\nmid N}$
of a non-CM elliptic curve $E/\Z[1/N]$ (Theorem~1.3). We also define a
lattice-grid stack with strict commuting partial shifts over $\sG^{\Z}$, but
we do not prove rigidity of global modifications, a comparison with
diagonal chains, or an unramified $\Pi^2$-extraction functor on
$\FLC(\sG^{\Phi})$; these are stated as open questions. We explicitly
distinguish what is proved from the valuation axiom \textup{(V)}, the tailed
$\Phi$-theory, and the conditional identification
$\FLC(U_{\sep})\simeq\Fin_{\mathrm{cont}}(\Pi^2)$.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}

\subsection*{What this paper does (in plain terms)}

In the collision-geometry programme of \cite{DA26b}, the arithmetic base for
two-legged absolute shtukas over $\Z[1/23]$ is built as a first-order
classifying topos $\sG^{\Z}$: its points are rings, either strictly henselian
local or a product of two strictly henselian local rings, carrying two systems
of mark ideals $I_{1,n},I_{2,n}$ (one per shtuka leg) and tail ideals
$K_{i,n}$ satisfying $K_{i,n+1}=I_{i,n}K_{i,n}$. This paper answers three
questions about that framework and records two that remain open:
\begin{itemize}
\item \textbf{Are finite covers determined by the separated locus?} \emph{Yes}
  (Theorem~\ref{thm:A}), for the theories of Section~\ref{sec:theories}, in
  which the valuation axiom is weakened to the domain axiom
  \textup{(V$'$)}: restriction of finite locally constant sheaves from
  $\sG^{\Z}$ to the separated locus $U_{\sep}^{\Z}$ is fully faithful.
\item \textbf{What happens if we adjoin a global Frobenius $\Phi$?} The
  enriched topos $\sG^{\Phi}$ splits into components detected by pairs of
  Frobenius conjugacy classes, while pullback of finite locally constant
  sheaves from $\sG^{\Z}$ stays faithful (Theorem~\ref{thm:C}).
\item \textbf{Can a coherent $\Phi$-topos unify all $p$-adic Dieudonn\'e
  modules of a non-CM elliptic curve?} \emph{No}, at least in the tail-free
  setting (Theorem~\ref{thm:D}): supersingular primes are infinite of density~$0$,
  which the first-order theory of $(W(\overline{\F}_p),\varphi_p)$ cannot
  separate from ordinary primes (Ax, B\'elair--Macintyre--Scanlon).
\item \textbf{Open.} Whether global modifications of split-weight bundles on
  $\sG^{\Z}$ are rigid, how the lattice-grid stack of
  Section~\ref{sec:rigidity} compares with diagonal chains, and whether
  $\FLC(\sG^{\Phi})$ admits an unramified $\Pi^2$-extraction functor
  (Questions~\ref{q:rigidity} and~\ref{q:extraction}).
\end{itemize}

\begin{table}[ht]
\centering
\caption{Overview of results, assumptions, and open boundaries.}
\label{tab:overview}
\small
\begin{tabular}{lp{3.9cm}p{3.1cm}p{3.0cm}}
\hline
Result & Statement & Status & Key boundary \\
\hline
Thm.\ 1.1 & $j^*\colon\FLC(\sG^{\Z})\hookrightarrow\FLC(U_{\sep}^{\Z})$ fully faithful & Proved under \textup{(V$'$)}, axioms in \S\ref{sec:theories} & Original \textup{(V)} open \\
Thm.\ 1.2 & $\sG^{\Phi}$ disconnected; $u^*$ faithful & Proved & $\Pi^2$-extraction open \\
Thm.\ 1.3 & No coherent rank-$2$ $\Phi$-shtuka for non-CM $E$ & Proved (tail-free $\sG^{\Phi,\mathrm{nt}}_N$) & Tailed case needs AKE \\
\S\ref{sec:rigidity} & Lattice-grid stack $\Sht^{\mathrm{grid}}$ & Definition only & Rigidity, comparison open \\
\hline
\end{tabular}
\end{table}

\subsection*{Formal setup}

Section~\ref{sec:theories} states the signatures and all axioms of the
theories $\mathbb T_{\mathrm{BD}}$, $\mathbb T^F_{\mathrm{BD}}$ and
$\mathbb T^{\Z}_{\mathrm{BD}}$ (Definition~\ref{def:theories}); here a
\emph{window} $F$ is a finite interval of $\Z$. Among the axioms is the domain
axiom
\begin{itemize}
\item[\textup{(V$'$)}] $ab\in I_{i,n} \;\vdash\; a\in I_{i,n} \vee b\in I_{i,n}$
  (each $A/I_{i,n}$ is an integral domain),
\end{itemize}
and optionally the torsion-free Horn axioms $px=0\vdash x=0$ ($p\neq 23$, or
more generally $p\nmid N$ over $\Z[1/N]$). Homomorphisms of models are
homomorphisms of structures; they carry each mark and each tail onto
generators of the corresponding ideal, $h(I^A_{i,n})B=I^B_{i,n}$ and
$h(K^A_{i,n})B=K^B_{i,n}$ (Lemma~\ref{lem:hom}). The separated locus of a
window theory is the open subtopos $U^F_{\sep}$ defined by the coherent
sentence
\[
  \sigma^F_{\sep}\;=\;\bigwedge_{n,m\in F}\exists a\,\exists b\,
  \bigl(a\in I_{1,n}\wedge b\in I_{2,m}\wedge a+b=1\bigr);
\]
on $\sG$ and $\sG^{\Z}$ it is defined by $I_{1,0}+I_{2,0}=A$. By
Corollary~\ref{cor:sep} these definitions agree modulo the theories,
$U^{\Z}_{\sep}$ is the pullback of every $U^F_{\sep}$, and at every point of
the separated locus each mark of leg $i$ is proper on the $i$-th local factor
and a unit on the other (Proposition~\ref{prop:classification}).

\subsection*{Main results}

\begin{theorem}[Finite-cover extension under \textup{(V$'$)}]\label{thm:A}
Let $\mathbb T$ be the base collision theory $\mathbb T_{\mathrm{BD}}$, a
window theory $\mathbb T_{\mathrm{BD}}^F$ ($F\subset\Z$ a finite interval), or
the full tower theory $\mathbb T_{\mathrm{BD}}^{\Z}$, as in
Definition~\ref{def:theories}, including \textup{(V$'$)}, with or without the
torsion-free Horn axioms. Let
$j\colon U_{\sep}\hookrightarrow\sT_{\mathbb T}=\Set[\mathbb T]$ be the
separated open subtopos of Definition~\ref{def:sep}. Then the restriction
functor
\[
  j^*\colon \FLC(\sT_{\mathbb T}) \longrightarrow \FLC(U_{\sep})
\]
is fully faithful.
\end{theorem}

\begin{theorem}[$\Phi$-enrichment]\label{thm:C}
Let $\sG^{\Z}$ be the tower topos of the theory including \textup{(V$'$)}
and the torsion-free Horn axioms, and let $\sG^{\Phi}$ be obtained from
$\sG^{\Z}$ by adjoining a ring automorphism
$\Phi$ shifting $I_{i,n}\mapsto I_{i,n+1}$ and $K_{i,n}\mapsto K_{i,n+1}$,
with forgetful map $u\colon\sG^{\Phi}\to\sG^{\Z}$, and put
$\Pi=\pi_1^{\et}(\Spec\Z[1/23])$.
\begin{enumerate}
\item $\sG^{\Phi}$ is disconnected. Every finite Galois quotient $G$
  of $\Pi$ gives a continuous surjection
  \[
    c_G\colon \pi_0(\sG^{\Phi}) \twoheadrightarrow \Conj(G)\times\Conj(G).
  \]
\item Pullback $u^*\colon\FLC(\sG^{\Z})\to\FLC(\sG^{\Phi})$ is faithful.
\end{enumerate}
\end{theorem}

\begin{theorem}[Tail-free Belair--Elkies obstruction]\label{thm:D}
Let $N\ge 2$, and let $\sG^{\Phi,\mathrm{nt}}_N$ be the \emph{tail-free}
$\Phi$-topos over $\Z[1/N]$ (marks $I_{i,n}$ and $\Phi$, no tail ideals
$K_{i,n}$). For any non-CM elliptic curve $E/\Z[1/N]$, there is no global
rank-$2$ $\Phi$-shtuka on $\sG^{\Phi,\mathrm{nt}}_N$ whose stalk at every
Witt model
\[
  \fW_p \;=\; \bigl(W(\overline{\F}_p),\, I_{i,n}=(p),\, \Phi=\varphi_p\bigr)
  \qquad (p\nmid N)
\]
is isomorphic to the Dieudonn\'e module $M_\triangle(E[p^\infty])(W(\overline{\F}_p))$.
\end{theorem}

\subsection*{Scope}

The first version of this paper also stated a rigidity theorem for global
modifications, an equivalence between the lattice-grid stack and a
diagonal-chain stack on the separated locus, and an unramified
$\Pi^2$-extraction functor on $\FLC(\sG^{\Phi})$. The arguments given there
did not establish these statements, and they are withdrawn; see
Remarks~\ref{rem:rigidity-gap} and~\ref{rem:extraction-gap} for what fails,
and Questions~\ref{q:rigidity} and~\ref{q:extraction} for the open problems.
In addition:
\begin{itemize}
\item In Theorem~\ref{thm:D}, the Witt model $(W(\overline{\F}_p),I_{i,n}=(p),\varphi_p)$
  admits no tails: $K_{i,n+1}=pK_{i,n}$ for all $n\in\Z$ would force
  $K_{i,0}\subseteq\bigcap_mp^mW(\overline{\F}_p)=0$ (Section~\ref{sec:bms}).
  Hence Theorem~\ref{thm:D} is proved unconditionally for the \emph{tail-free}
  $\Phi$-topos $\sG^{\Phi,\mathrm{nt}}_N$. Extending it to the tailed theory
  $\mathbb T_{\mathrm{BD}}^{\Phi}$ would require a valued-difference-field
  AKE theorem for $(W(\cO_{\mathbf C_p^\flat}),\nu_p,\varphi_p)$ beyond
  \cite{BMS07}.
\end{itemize}
Likewise, Theorem~\ref{thm:A} proves fullness of $j^*$ under \textup{(V$'$)} (the
original valuation axiom \textup{(V)} remains open, since the universal
models of Section~\ref{sec:universal} do not satisfy it; see
Remark~\ref{rem:Vprime}). Windows are finite intervals; theories with tails
indexed by finite sets with gaps are not considered. Theorem~\ref{thm:A}
alone gives only full faithfulness; any identification
$\FLC(\sG^{\Z})\simeq\Fin_{\mathrm{cont}}(\Pi^2)$ would additionally need the
separated identification $\FLC(U_{\sep})\simeq\Fin_{\mathrm{cont}}(\Pi^2)$
and essential surjectivity, which we do not prove here.

\subsection*{Changes in version 3}

The moderator of version~2 observed that the axioms of the collision
theories, their windows and their homomorphisms were not specified, and that
the proof of Lemma~2.1 of version~2 passed without justification from
separation at index~$0$ to the placement of all marks of each leg on one
factor. In this version:
\begin{enumerate}
\item Section~\ref{sec:theories} is new. It gives the signatures and all
  axioms as coherent sequents (Definition~\ref{def:theories}), defines
  homomorphisms and proves that they carry marks and tails onto generators
  of the marks and tails (Lemma~\ref{lem:hom}), and proves the classification of models
  (Proposition~\ref{prop:classification}). The placement of all marks of a
  leg on one factor is derived there from the exclusivity axiom (X) and the
  henselian axioms (H). The separated locus is now defined by comaximality
  of all leg-$1$ marks with all leg-$2$ marks, and is shown to coincide with
  the locus $I_{1,n}+I_{2,m}=A$ for any single pair $n,m$
  (Corollary~\ref{cor:sep}). Connectedness,
  used for injectivity in Theorem~\ref{thm:A} and in Theorem~\ref{thm:C}, is
  proved (Proposition~\ref{prop:connected}).
\item The proof of Theorem~\ref{thm:A} (Section~\ref{sec:cover-ext}) is
  rewritten. The ideals $J_i$ in the separation links now contain only the
  marks of leg $i$; in version~2 they could contain a tail generator that
  is a unit on a separated factor. The prime of a universal model mapping to
  a given model is not determined by the residue characteristic, as
  version~2 asserted; Lemma~\ref{lem:independence} now compares universal
  models at different primes and absorbs the Galois ambiguity of strict
  henselizations through the separation links. The ultraproduct and
  definability steps are proved (Lemmas~\ref{lem:ultra}
  and~\ref{lem:definable}); the latter replaces the appeal to Keisler--Shelah
  and to the relativized homomorphism preservation theorem by a direct
  compactness proof. The descent from $\sG^{\Z}$ to a window is proved
  (Lemma~\ref{lem:descent}).
\item The axioms used in Theorems~\ref{thm:C} and~\ref{thm:D} are now
  explicit (Sections~\ref{sec:phi} and~\ref{sec:bms}). Theorem~\ref{thm:A} is now stated for the explicit theories of
  Definition~\ref{def:theories}; Theorems~\ref{thm:C} and~\ref{thm:D} are
  unchanged in content.
\end{enumerate}

\section{The collision theories}\label{sec:theories}

This section states the theories of Theorem~\ref{thm:A} completely and proves
the structural facts used later. Besides standard facts on henselian rings
and on classifying topoi, which we recall with references, nothing is used
that is not proved here.

\emph{Conventions.} A \emph{window} is a finite interval
$F=\{a,a+1,\dots,b\}\subset\Z$; every finite subset of $\Z$ lies in a
window, and windows are directed under inclusion. Coherent formulas are built
from atomic formulas by $\top,\bot,\wedge,\vee,\exists$; they are exactly the
positive existential formulas of first-order logic, and they are preserved
by homomorphisms of structures. A coherent sequent $\varphi\vdash\psi$ has as
context all free variables, and means $\forall\vec x\,(\varphi\to\psi)$.

\subsection{Signatures and axioms}

\begin{definition}[Signatures]\label{def:signature}
For a window $F$, the signature $\Sigma^F$ has one sort, constants $0,1$,
function symbols $+,-,\cdot$, and unary relation symbols $\mu_{i,n}$
(generators of marks) and $\tau_{i,n}$ (generators of tails) for
$i\in\{1,2\}$ and $n\in F$. The signature $\Sigma_{\mathrm{BD}}$ has only
$0,1,+,-,\cdot,\mu_{1,0},\mu_{2,0}$, and $\Sigma^{\Z}=\bigcup_F\Sigma^F$. For a
relation symbol $\pi$ we use the coherent abbreviations
\begin{align*}
  x\in\langle\pi\rangle &\;:\equiv\; \exists g\,\exists c\,
     \bigl(\pi(g)\wedge x=cg\bigr),\\
  x\in J_{n,m} &\;:\equiv\; \exists g\,\exists h\,\exists c\,
     \bigl(\mu_{1,n}(g)\wedge\mu_{2,m}(h)\wedge x=cgh\bigr),
\end{align*}
and we write $I_{i,n}=\langle\mu_{i,n}\rangle$ (\emph{marks}) and
$K_{i,n}=\langle\tau_{i,n}\rangle$ (\emph{tails}). An integer $k$ stands for
the term $\pm(1+\dots+1)$. For $d\ge1$ and variables
$\vec a=(a_0,\dots,a_{d-1})$ let $f(T)=T^d+a_{d-1}T^{d-1}+\dots+a_0$; then
$f(\alpha)$, $f'(\alpha)$ and the discriminant $\Delta_d(\vec a)$ of $f$ (a
polynomial in $\vec a$ with integer coefficients) are terms.
\end{definition}

\begin{definition}[The collision theories]\label{def:theories}
Let $F$ be a window. The theory $\mathbb T^F_{\mathrm{BD}}$ over $\Sigma^F$
consists of the following coherent sequents, for all $i\in\{1,2\}$, all
$n,m\in F$, all $d\ge1$ and all $\pi\in\{\mu_{i,n},\tau_{i,n}\}$. In (L) and
(V$'$) we write $I$ for $I_{i,n}$, and in (H) we write $J$ for $J_{n,m}$.
\begin{itemize}
\item[(R)] The axioms of commutative rings with $1$, and
  $\top\vdash\exists y\,(23\cdot y=1)$.
\item[(P1)] $\top\vdash\exists x\,\pi(x)$.
\item[(P2)] $\pi(x)\wedge\pi(y)\vdash\exists u\,\exists v\,(uv=1\wedge y=ux)$.
\item[(P3)] $\pi(x)\wedge uv=1\vdash\pi(ux)$.
\item[(P4)] $\pi(x)\wedge xy=0\vdash y=0$.
\item[(T)] $\tau_{i,n}(x)\wedge\mu_{i,n}(y)\vdash\tau_{i,n+1}(xy)$, whenever
  $n+1\in F$.
\item[(L1)] $1\in I\vdash\bot$.
\item[(L2)] $\top\vdash\exists y\,(xy-1\in I)\ \vee\ \exists y\,((1-x)y-1\in I)$.
\item[(L3$_d$)] $f'(\alpha)w-1\in I\ \vdash\ \exists y\,(f(\alpha)y-1\in I)\
  \vee\ \exists t\,\bigl(f(\alpha+f(\alpha)t)\in I\bigr)$.
\item[(L4$_d$)] $\Delta_d(\vec a)\,w-1\in I\ \vdash\ \exists\alpha\,(f(\alpha)\in I)$.
\item[(X)] $x\in I_{i,n}\wedge y\in I_{i,m}\wedge x+y=1\ \vdash\ \bot$.
\item[(H1)] $x\in J\vdash\exists y\,\bigl((1+x)y=1\bigr)$.
\item[(H2$_d$)] $f(\alpha)\in J\wedge f'(\alpha)w-1\in J\ \vdash\
  \exists\beta\,\bigl(f(\beta)=0\wedge\beta-\alpha\in J\bigr)$.
\item[(V$'$)] $xy\in I\vdash x\in I\vee y\in I$.
\end{itemize}
The \emph{torsion-free Horn axioms} are the sequents
(Tor$_p$) $p\cdot x=0\vdash x=0$, one for each prime $p\neq23$; they are
optional throughout. The base theory $\mathbb T_{\mathrm{BD}}$ over
$\Sigma_{\mathrm{BD}}$ consists of the axioms above for $F=\{0\}$ that do not
mention tails: (R), (P1)--(P4) for $\pi=\mu_{i,0}$, (L), (X), (H) and (V$'$).
Finally $\mathbb T^{\Z}_{\mathrm{BD}}=\bigcup_F\mathbb T^F_{\mathrm{BD}}$,
the union over all windows. The collision topoi are the classifying topoi
$\sG=\Set[\mathbb T_{\mathrm{BD}}]$, $\sG^F=\Set[\mathbb T^F_{\mathrm{BD}}]$
and $\sG^{\Z}=\Set[\mathbb T^{\Z}_{\mathrm{BD}}]$; they are coherent topoi.
\end{definition}

\begin{remark}[Reading the axioms]\label{rem:axioms}
By Lemma~\ref{lem:hom}, (P) says that $\pi$ is the set of \emph{all}
generators of the principal ideal $\langle\pi\rangle$, which has a regular
generator, and (T) says that $K_{i,n+1}=I_{i,n}K_{i,n}$. By
Lemma~\ref{lem:hensel}, (L) says that every $A/I_{i,n}$ is a strictly
henselian local ring. (H) is a henselian condition along the products
$I_{1,n}I_{2,m}$, and (X) says that two marks of the same leg are never
comaximal. In fact (X) follows from (L) and (H1). Let $\fm_{i,n}$ be the
unique maximal ideal containing $I_{i,n}$ (by (L), $A/I_{i,n}$ is local), and
suppose $\fm_{1,n}\neq\fm_{1,m}$. Fix $c\in F$. By (H1),
$I_{1,n}I_{2,c}$ lies in the Jacobson radical, so $\fm_{1,m}$ contains
$I_{1,n}$ or $I_{2,c}$. It cannot contain $I_{1,n}$, since then it would equal
$\fm_{1,n}$, so $\fm_{1,m}=\fm_{2,c}$. Symmetrically $\fm_{1,n}=\fm_{2,c}$,
a contradiction. The same argument applies to leg~$2$. Hence $I_{i,n}$ and
$I_{i,m}$ lie in a common maximal ideal and are not comaximal. We keep (X)
in the list for readability. Tails are not required to be proper. The axioms record properties
of the native test rings of \cite[Section~4]{DA26b} (Remark~\ref{rem:native});
native rings are not used in Sections~\ref{sec:theories}
and~\ref{sec:cover-ext}.
\end{remark}

\subsection{Algebraic lemmas and the classification of models}

\begin{lemma}[Henselian quotients]\label{lem:hensel}
Let $R$ be a ring.
\begin{enumerate}
\item If $R$ is henselian local, $f\in R[T]$ is monic, and $\alpha\in R$
  satisfies $f'(\alpha)\in R^\times$ and $f(\alpha)\in\fm_R$, then
  $f(\alpha+f(\alpha)t)=0$ for some $t\in R$.
\item $R$ satisfies (L1)--(L4$_d$) for all $d$, read with $I=0$, if and only
  if $R$ is a strictly henselian local ring. Hence a $\Sigma^F$-structure
  satisfying (R) and (P) satisfies (L) for $I_{i,n}$ if and only if
  $A/I_{i,n}$ is a strictly henselian local ring.
\item If $R$ is a henselian local ring or a product of two henselian local
  rings, and $J=gR$ is contained in the Jacobson radical of $R$, then (H1)
  and (H2$_d$) hold for $J$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By Taylor expansion $f(\alpha+h)=f(\alpha)+f'(\alpha)h+h^2q(h)$ with
$q\in R[h]$. Hence $f(\alpha+f(\alpha)t)=f(\alpha)G(t)$ with
$G(t)=1+f'(\alpha)t+f(\alpha)t^2q(f(\alpha)t)=\sum_{k=0}^dg_kt^k$, where
$g_0=1$, $g_1=f'(\alpha)$ (for $d=1$, $g_1=1$), and $g_k\in f(\alpha)R$ for
$k\ge2$. The reversed polynomial $G^*(s)=\sum_kg_ks^{d-k}$ is monic of
degree $d$ and reduces modulo $\fm_R$ to $s^{d-1}(s+\bar g_1)$ with
$\bar g_1\neq0$. So $-\bar g_1$ is a simple root, and it lifts to a root
$s\in R^\times$ of $G^*$. For $t=s^{-1}$ we get $G(t)=t^dG^*(s)=0$.

(2) Read with $I=0$, (L1) and (L2) say that $R$ is a nonzero local ring.
Suppose $R$ is strictly henselian local. In (L3$_d$), if $f(\alpha)$ is not a
unit then $f(\alpha)\in\fm_R$, and (1) gives $t$. In (L4$_d$), a unit
discriminant makes $\bar f$ a separable polynomial of degree $d\ge1$ over the
separably closed residue field; it has a simple root, which lifts to a root
of $f$. Conversely, suppose (L1)--(L4$_d$) hold. If $\bar\alpha$ is a simple
root of $\bar f$, then $f(\alpha)\in\fm_R$ and $f'(\alpha)\in R^\times$, so
the first disjunct of (L3$_d$) fails and $\alpha+f(\alpha)t$ is a root of $f$
lifting $\bar\alpha$: $R$ is henselian. A separable monic polynomial of degree
$d\ge1$ over the residue field lifts to a monic $f$ with unit discriminant,
and (L4$_d$) gives a root: the residue field is separably closed. For the
second statement, $x\in I_{i,n}$ expresses membership in the ideal
$I_{i,n}$ (Lemma~\ref{lem:hom}), and every element of $A/I_{i,n}$ lifts to
$A$, so (L) for $I_{i,n}$ in $A$ is (L) with $I=0$ in $A/I_{i,n}$.

(3) (H1) holds since $J$ lies in the Jacobson radical. For (H2$_d$) in the
local case, $f(\alpha)\in J\subseteq\fm_R$, and $f'(\alpha)$ is a unit
modulo $J\subseteq\fm_R$, hence a unit; by (1),
$\beta=\alpha+f(\alpha)t$ is a root with $\beta-\alpha\in f(\alpha)R\subseteq J$.
In the product case $J=J_1\times J_2$ with $J_k$ in the maximal ideal of the
$k$-th factor, and we argue componentwise.
\end{proof}

\begin{definition}[Homomorphisms]\label{def:hom}
A \emph{homomorphism of models} is a homomorphism of $\Sigma$-structures, that
is, a ring homomorphism $h\colon A\to B$ with $h(\pi^A)\subseteq\pi^B$ for
every relation symbol $\pi$. These are the natural transformations between
the corresponding points of the classifying topos
(Lemma~\ref{lem:topos}).
\end{definition}

\begin{lemma}[Marks go onto generators of marks]\label{lem:hom}
Let $A$ and $B$ be $\Sigma^F$-structures satisfying (R) and (P).
\begin{enumerate}
\item For each $\pi$, the ideal $\langle\pi\rangle^A$ is principal and
  generated by a non-zero-divisor, any two of its generators differ by a
  unit, and $\pi^A$ is the set of all generators of $\langle\pi\rangle^A$.
\item A ring homomorphism $h\colon A\to B$ is a homomorphism of models if and
  only if $h(\langle\pi\rangle^A)B=\langle\pi\rangle^B$ for every $\pi$, if
  and only if for every $\pi$ it maps one element of $\pi^A$ to a generator
  of $\langle\pi\rangle^B$. In particular a homomorphism satisfies $h(I^A_{i,n})B=I^B_{i,n}$ and
  $h(K^A_{i,n})B=K^B_{i,n}$ for every mark and every tail.
\item If (T) holds, then $K_{i,n+1}=I_{i,n}K_{i,n}$ whenever $n,n+1\in F$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By (P1) and (P2) all elements of $\pi^A$ generate the same principal
ideal $\langle\pi\rangle^A$; by (P4) its generators in $\pi^A$ are
non-zero-divisors. If $x\in\pi^A$ and $y$ is any generator, then $y=cx$ and
$x=dy$, so $(1-cd)x=0$, hence $cd=1$ and $y\in\pi^A$ by (P3). The same
computation shows that two generators differ by a unit.
(2) If $h(\pi^A)\subseteq\pi^B$, then for $x\in\pi^A$ the element $h(x)$
generates $\langle\pi\rangle^B$, so $h(\langle\pi\rangle^A)B=h(x)B=\langle\pi\rangle^B$.
If $h(x)$ generates $\langle\pi\rangle^B$ for one $x\in\pi^A$, then so does
$h(ux)=h(u)h(x)$ for every unit $u$, and $h(\pi^A)\subseteq\pi^B$ by~(1).
(3) For $x\in\tau_{i,n}^A$ and $y\in\mu_{i,n}^A$, the element $xy$ generates
$I_{i,n}K_{i,n}$ and lies in $\tau^A_{i,n+1}$ by (T).
\end{proof}

\begin{proposition}[Classification of models]\label{prop:classification}
Let $A$ be a model of $\mathbb T^F_{\mathrm{BD}}$ for a window $F$, or of
$\mathbb T_{\mathrm{BD}}$ (then $F=\{0\}$), with or without \textup{(V$'$)}
and the torsion-free Horn axioms. Fix $c\in F$. Exactly one of the following
holds.
\begin{itemize}
\item[(coll)] $A$ is a strictly henselian local ring and
  $I_{i,n}\subseteq\fm_A$ for all $i\in\{1,2\}$, $n\in F$.
\item[(sep)] $A$ has exactly two maximal ideals $\fm_1\neq\fm_2$, and
  $I_{i,n}\subseteq\fm_i$, $I_{i,n}\not\subseteq\fm_{3-i}$ for all $i,n$. There
  is a unique idempotent $e\in A$ with $e\in\fm_2$ and $1-e\in\fm_1$; it
  satisfies $e\in I_{2,c}$ and $1-e\in I_{1,c}$, so it does not depend on $c$.
  The rings $N_1=A/(1-e)$ and $N_2=A/(e)$ are strictly henselian local,
  $A\cong N_1\times N_2$, and for all $n,m\in F$
  \[
    I_{1,n}N_1\subseteq\fm_{N_1},\quad I_{2,m}N_1=N_1,\quad
    I_{2,m}N_2\subseteq\fm_{N_2},\quad I_{1,n}N_2=N_2 .
  \]
  In particular $I_{1,n}+I_{2,m}=A$ for all $n,m\in F$.
\end{itemize}
Conversely, let $A$ be a $\Sigma^F$-structure satisfying (R), (P) and (T).
If $A$ is a strictly henselian local ring in which all $I_{i,n}$ are proper,
or if $A\cong N_1\times N_2$ with strictly henselian local $N_i$ such that the
four displayed conditions hold, then $A$ satisfies (L), (X) and (H); it
satisfies \textup{(V$'$)} if and only if every $A/I_{i,n}$ is a domain.
\end{proposition}

\begin{proof}
By Lemmas~\ref{lem:hom} and~\ref{lem:hensel}(2), each $A/I_{i,n}$ is strictly
henselian local; let $\fm_{i,n}$ be the unique maximal ideal of $A$ containing
$I_{i,n}$. By (X), $I_{i,n}+I_{i,m}\neq A$, so a maximal ideal contains both,
and $\fm_{i,n}=\fm_{i,m}=:\fm_i$ for all $n,m\in F$. By (H1) the principal
ideal $J_{c,c}=I_{1,c}I_{2,c}$ lies in the Jacobson radical, so every maximal
ideal contains $I_{1,c}$ or $I_{2,c}$ and $\operatorname{Max}A=\{\fm_1,\fm_2\}$.

\emph{Case $\fm_1=\fm_2=:\fm$.} Then $A$ is local, all marks lie in $\fm$,
and the residue field of $A$ is that of $A/I_{1,c}$, which is separably
closed. Let $f\in A[T]$ be monic and $\bar a\in A/\fm$ a simple root of
$\bar f$. As $A/I_{k,c}$ is henselian with residue field $A/\fm$, there are
$\beta_k\in A$ with $f(\beta_k)\in I_{k,c}$ and $\bar\beta_k=\bar a$
($k=1,2$). In the local ring $A/(I_{1,c}+I_{2,c})$ both $\beta_k$ are roots of
$f$ lifting $\bar a$, and $f(y)-f(x)=(y-x)(f'(x)+(y-x)r)$ shows that such a
root is unique. So $\beta_1-\beta_2=x_1+x_2$ with $x_k\in I_{k,c}$, and
$\gamma=\beta_1-x_1=\beta_2+x_2$ satisfies
$f(\gamma)\in I_{1,c}\cap I_{2,c}$ and $f'(\gamma)\in A^\times$. Put
$\gamma'=\gamma-f(\gamma)f'(\gamma)^{-1}$. By Taylor expansion
$f(\gamma')\in f(\gamma)^2A\subseteq(I_{1,c}\cap I_{2,c})^2\subseteq J_{c,c}$,
and $f'(\gamma')\in A^\times$. By (H2$_d$) there is a root $\beta$ of $f$
with $\beta-\gamma'\in J_{c,c}$, and $\beta$ lifts $\bar a$. Hence $A$ is
strictly henselian: case (coll).

\emph{Case $\fm_1\neq\fm_2$.} A maximal ideal containing $I_{1,n}+I_{2,m}$
would equal both $\fm_1$ and $\fm_2$, so $I_{1,n}+I_{2,m}=A$; and
$I_{i,n}\not\subseteq\fm_{3-i}$ since $\fm_i$ is the only maximal ideal
containing $I_{i,n}$. Write $1=a+b$ with $a\in I_{1,c}$, $b\in I_{2,c}$. For
$f=T^2-T$ we have $f(b)=-ab\in J_{c,c}$ and $f'(b)^2=1+4(b^2-b)$, so
$f'(b)\cdot f'(b)-1\in J_{c,c}$. By (H2$_2$) there is $e$ with $e^2=e$ and
$e-b\in J_{c,c}$. Then $e\in I_{2,c}\subseteq\fm_2$ and
$1-e=a+(b-e)\in I_{1,c}\subseteq\fm_1$. If $e'$ is another idempotent with
$e'\in\fm_2$ and $1-e'\in\fm_1$, then $e(1-e')$ and $e'(1-e)$ are idempotents
in $\fm_1\cap\fm_2$, the Jacobson radical, hence $0$, and $e=ee'=e'$. The
maximal ideals of $N_1=A/(1-e)$ correspond to those of $A$ containing $1-e$;
this is $\fm_1$ but not $\fm_2$. So $N_1$ is local with maximal ideal
$\fm_1N_1$; as $I_{1,n}\subseteq\fm_1$ and $I_{2,m}\not\subseteq\fm_1$, we get
$I_{1,n}N_1\subseteq\fm_{N_1}$ and $I_{2,m}N_1=N_1$. The same holds for
$N_2$ with the legs exchanged, and $A\cong N_1\times N_2$ since $e$ is
idempotent. The residue field of $N_1$ is $A/\fm_1$, that of $A/I_{1,c}$,
which is separably closed. For henselianity let $f\in N_1[T]$ be monic of
degree $d$, with a simple root $\bar a$ modulo $\fm_{N_1}$. Since
$1-e\in I_{1,c}$, we have $N_1/I_{1,c}N_1=A/I_{1,c}$, which is henselian; so
there is $\beta_1\in N_1$ with $f(\beta_1)\in I_{1,c}N_1$ lifting $\bar a$,
and $f'(\beta_1)\in N_1^\times$. In $A=N_1\times N_2$ consider the monic
polynomial $F=(f,(T-1)T^{d-1})$ of degree $d$ and $\alpha=(\beta_1,1)$. Since
$J_{c,c}=I_{1,c}N_1\times I_{2,c}N_2$, we have $F(\alpha)=(f(\beta_1),0)\in J_{c,c}$
and $F'(\alpha)=(f'(\beta_1),1)\in A^\times$. By (H2$_d$), $F$ has a root
congruent to $\alpha$ modulo $J_{c,c}$, whose first component is a root of
$f$ lifting $\bar a$. The same argument applies to $N_2$: case (sep).

The two cases exclude each other, since a local ring has one maximal ideal.

Conversely, in the local case every $A/I_{i,n}$ is a quotient of a strictly
henselian local ring by a proper ideal, hence strictly henselian local, so
(L) holds by Lemma~\ref{lem:hensel}(2); (X) holds as $I_{i,n}+I_{i,m}\subseteq\fm_A$;
and (H) holds by Lemma~\ref{lem:hensel}(3), as $J_{n,m}\subseteq\fm_A$. In
the product case $A/I_{1,n}\cong N_1/I_{1,n}N_1$ and
$A/I_{2,m}\cong N_2/I_{2,m}N_2$ are strictly henselian local;
$I_{i,n}+I_{i,m}$ lies in the preimage of $\fm_{N_i}$; and
$J_{n,m}=I_{1,n}N_1\times I_{2,m}N_2\subseteq\fm_{N_1}\times\fm_{N_2}$, the
Jacobson radical, so Lemma~\ref{lem:hensel}(3) applies. The last assertion
is the definition of \textup{(V$'$)}.
\end{proof}

\subsection{Classifying topoi and the separated locus}

We use the following standard facts.

\begin{lemma}[Classifying topoi]\label{lem:topos}
Let $\mathbb T$ be a coherent theory over a signature $\Sigma$. For a
coherent formula $\varphi(\vec x)$ let $\llbracket\varphi\rrbracket$ be the
corresponding coherent object of $\Set[\mathbb T]$.
\begin{enumerate}
\item Points $\Set\to\Set[\mathbb T]$ correspond to $\Set$-models of
  $\mathbb T$, and natural transformations between points to homomorphisms
  of models \cite[Chapter~X]{MM}. For an object $X$ and a model $A$ write
  $X(A)$ for the stalk; a homomorphism $h\colon A\to B$ induces a map
  $X(h)\colon X(A)\to X(B)$, functorially and naturally in $X$, and
  $\llbracket\varphi\rrbracket(A)=\varphi(A)$ with
  $\llbracket\varphi\rrbracket(h)=h$.
\item (Deligne) $\Set[\mathbb T]$ has enough points
  \cite[Exp.~VI, Prop.~9.0]{SGA4}. Hence a coherent sequent valid in all
  $\Set$-models of $\mathbb T$ is provable in $\mathbb T$, two morphisms
  $X\rightrightarrows Y$ that agree on all stalks are equal, and a
  subobject of $X$ that contains all stalks of $X$ is $X$.
\item Every complemented subobject of $\llbracket\varphi(\vec x)\rrbracket$
  equals $\llbracket\psi(\vec x)\rrbracket$ for a coherent formula $\psi$
  with $\psi\vdash\varphi$. In particular the complemented subobjects of $1$
  are $\llbracket\varepsilon\rrbracket$ for coherent sentences
  $\varepsilon$, with complements of the same form.
\item For a coherent sentence $\sigma$, the open subtopos
  $\Set[\mathbb T]/\llbracket\sigma\rrbracket$ is the classifying topos of
  $\mathbb T\cup\{\top\vdash\sigma\}$; its points are the models of
  $\mathbb T$ satisfying $\sigma$.
\item If $\mathbb T\subseteq\mathbb T'$ over $\Sigma\subseteq\Sigma'$, taking
  reducts is induced by a geometric morphism
  $\pi\colon\Set[\mathbb T']\to\Set[\mathbb T]$ with
  $\pi^*\llbracket\varphi\rrbracket=\llbracket\varphi\rrbracket$ for coherent
  $\Sigma$-formulas $\varphi$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1), (2), (4) and (5) are standard \cite[Chapter~X]{MM}, \cite{SGA4}; in (2),
$\llbracket\varphi\rrbracket\le\llbracket\psi\rrbracket$ holds if and only
if $\varphi\vdash_{\mathbb T}\psi$, and it can be tested on points. For (3),
every subobject of $\llbracket\varphi\rrbracket$ is a union of subobjects
$\llbracket\psi\rrbracket$ with $\psi\vdash\varphi$. If $S\vee S'$ is all of
$\llbracket\varphi\rrbracket$ and $S\wedge S'=0$, compactness of the coherent
object $\llbracket\varphi\rrbracket$ gives finite disjunctions $\psi$ and
$\psi'$ with $\llbracket\psi\rrbracket\le S$,
$\llbracket\psi'\rrbracket\le S'$ and
$\llbracket\psi\rrbracket\vee\llbracket\psi'\rrbracket=\llbracket\varphi\rrbracket$.
Then
$S=(S\wedge\llbracket\psi\rrbracket)\vee(S\wedge\llbracket\psi'\rrbracket)
=\llbracket\psi\rrbracket$.
\end{proof}

\begin{definition}[Separated and collided models; the separated locus]\label{def:sep}
A model of $\mathbb T_{\mathrm{BD}}$ or $\mathbb T^F_{\mathrm{BD}}$ is
\emph{collided} or \emph{separated} according to the case of
Proposition~\ref{prop:classification}; a model of $\mathbb T^{\Z}_{\mathrm{BD}}$
is separated if its reducts to all windows are. For $n,m$ put
\[
  \sigma_{n,m}\;:\equiv\;\exists x\,\exists y\,
  \bigl(x\in I_{1,n}\wedge y\in I_{2,m}\wedge x+y=1\bigr),
  \qquad
  \sigma^F_{\sep}\;:\equiv\;\bigwedge_{n,m\in F}\sigma_{n,m}.
\]
The \emph{separated locus} is the open subtopos
$U^F_{\sep}=\llbracket\sigma^F_{\sep}\rrbracket$ of $\sG^F$, and
$U_{\sep}=\llbracket\sigma_{0,0}\rrbracket$ in $\sG$, respectively
$U^{\Z}_{\sep}=\llbracket\sigma_{0,0}\rrbracket$ in $\sG^{\Z}$. Tails do not
enter the definition. In a separated model the tails are arbitrary principal
ideals with regular generators, satisfying the recursion (T) on each factor.
\end{definition}

\begin{corollary}[The separated locus]\label{cor:sep}
\begin{enumerate}
\item For every window $F$ and all $n,m\in F$, the theory
  $\mathbb T^F_{\mathrm{BD}}$ proves $\sigma_{n,m}\vdash\sigma^F_{\sep}$ and
  $\sigma^F_{\sep}\vdash\sigma_{n,m}$. Hence
  $U^F_{\sep}=\llbracket\sigma_{n,m}\rrbracket$ for all $n,m\in F$; in
  particular $U^F_{\sep}$ is the locus $I_{1,0}+I_{2,0}=A$ if $0\in F$. The
  points of $U^F_{\sep}$ are exactly the separated models, and at each of
  them every mark of leg $i$ is proper on the factor $N_i$ and a unit on
  $N_{3-i}$.
\item In $\mathbb T^{\Z}_{\mathrm{BD}}$ all the $\sigma_{n,m}$ ($n,m\in\Z$)
  are equivalent. For every window $F$, the geometric morphism
  $\pi_F\colon\sG^{\Z}\to\sG^F$ of Lemma~\ref{lem:topos}(5) satisfies
  $\pi_F^*U^F_{\sep}=U^{\Z}_{\sep}$. The points of $U^{\Z}_{\sep}$ are the
  separated models of $\mathbb T^{\Z}_{\mathrm{BD}}$, equivalently the models in
  which $I_{1,n}+I_{2,m}=A$ for all $n,m\in\Z$.
\item There is no homomorphism from a separated model to a collided model.
\end{enumerate}
\end{corollary}

\begin{proof}
(1) By Proposition~\ref{prop:classification}, a collided model satisfies no
$\sigma_{n,m}$, since all marks lie in its maximal ideal, and a separated
model satisfies all of them. So the sequents are valid in all models and
hence provable (Lemma~\ref{lem:topos}(2)). The description of the points is
Lemma~\ref{lem:topos}(4) together with the proposition. (2) Any two pairs of
indices lie in a common window, and $\pi_F^*$ preserves
$\llbracket\sigma_{0,0}\rrbracket$, or $\llbracket\sigma_{n,m}\rrbracket$ with
$n,m\in F$ if $0\notin F$. (3) Homomorphisms preserve the coherent sentence
$\sigma_{c,c}$, which is false in collided models.
\end{proof}

\subsection{Universal models and connectedness}\label{sec:universal}

\begin{lemma}[Strict henselizations]\label{lem:sh}
Let $R$ be a ring, $\mathfrak q\subset R$ a prime ideal, and $R^{\sh}_{\mathfrak q}$
a strict henselization of $R_{\mathfrak q}$, for a chosen separable closure of
$\kappa(\mathfrak q)$.
\begin{enumerate}
\item $R\to R^{\sh}_{\mathfrak q}$ is ind-\'etale, and
  $R_{\mathfrak q}\to R^{\sh}_{\mathfrak q}$ is faithfully flat. If
  $R_{\mathfrak q}$ is regular, respectively a normal domain, then so is
  $R^{\sh}_{\mathfrak q}$.
\item For an ideal $\mathfrak a\subseteq\mathfrak q$, the ring
  $R^{\sh}_{\mathfrak q}/\mathfrak aR^{\sh}_{\mathfrak q}$ is a strict
  henselization of $R/\mathfrak a$ at $\mathfrak q/\mathfrak a$.
\item If $B$ is a strictly henselian local ring, every local homomorphism
  $R_{\mathfrak q}\to B$ extends to a local homomorphism
  $R^{\sh}_{\mathfrak q}\to B$, and two such extensions differ by an
  $R_{\mathfrak q}$-automorphism of $R^{\sh}_{\mathfrak q}$.
\item If $R\to R'$ is ind-\'etale and $\mathfrak q'\subset R'$ lies over
  $\mathfrak q$, then $R'^{\sh}_{\mathfrak q'}$ is a strict henselization of
  $R$ at $\mathfrak q$, in particular isomorphic to $R^{\sh}_{\mathfrak q}$
  as an $R$-algebra.
\item If $\mathfrak p\subseteq\mathfrak q$ are primes of $R$, there is an
  $R$-algebra homomorphism $R^{\sh}_{\mathfrak q}\to R^{\sh}_{\mathfrak p}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1), (2), (4) and the first half of (3) are standard
\cite[\S18.8]{EGA4}, \cite{Stacks}. More precisely, the local homomorphisms
$R^{\sh}_{\mathfrak q}\to B$ extending a given local homomorphism
$R_{\mathfrak q}\to B$ correspond bijectively to the
$\kappa(\mathfrak q)$-embeddings $\kappa(\mathfrak q)^{\sep}\to\kappa_B$.
Two such embeddings have the same image, the separable closure of
$\kappa(\mathfrak q)$ in $\kappa_B$, so they differ by some
$g\in\Gal(\kappa(\mathfrak q)^{\sep}/\kappa(\mathfrak q))$. Applying the
correspondence to $R_{\mathfrak q}\to R^{\sh}_{\mathfrak q}$ gives an
$R_{\mathfrak q}$-automorphism $\tilde g$ of $R^{\sh}_{\mathfrak q}$
inducing $g$; then the two extensions differ by $\tilde g$, by uniqueness.
For (5), $\mathfrak pR_{\mathfrak q}$ is a prime of $R_{\mathfrak q}$, so by
faithful flatness some prime $\mathfrak P$ of $R^{\sh}_{\mathfrak q}$ lies
over $\mathfrak p$. By (4), applied to the ind-\'etale map
$R\to R^{\sh}_{\mathfrak q}$, the canonical map
$R^{\sh}_{\mathfrak q}\to(R^{\sh}_{\mathfrak q})^{\sh}_{\mathfrak P}$ is an
$R$-algebra homomorphism into a strict henselization of $R$ at $\mathfrak p$.
\end{proof}

\begin{definition}[Universal rings and models]\label{def:universal}
For a window $F$ with $a=\min F$, let
\[
  P \;=\; \Z[1/23]\bigl[\kappa_1,\kappa_2,\iota_{i,n}\ (i\in\{1,2\},\,n\in F)\bigr],
  \qquad
  \kappa_{i,n}\;=\;\kappa_i\prod_{a\le m<n}\iota_{i,m}
\]
for $n\in F$,
and $\widetilde P=P[U_{i,n}^{\pm1},V_i^{\pm1}\ (i\in\{1,2\},\,n\in F)]$. For
$\mathbb T_{\mathrm{BD}}$ put $P=\Z[1/23][\iota_{1,0},\iota_{2,0}]$ and
$\widetilde P=P[U_{1,0}^{\pm1},U_{2,0}^{\pm1}]$. Let $R\in\{P,\widetilde P\}$,
let $Q_0\subset R$ be the ideal generated by all $\iota_{i,n}$, and let
$J_i\subset R$ be the ideal generated by the $\iota_{i,n}$, $n\in F$. For a
prime $\mathfrak q\supseteq Q_0$, the \emph{universal model}
$R^{\sh}_{\mathfrak q}$ is the $\Sigma^F$-structure with
$\mu_{i,n}=(R^{\sh}_{\mathfrak q})^\times\iota_{i,n}$ and
$\tau_{i,n}=(R^{\sh}_{\mathfrak q})^\times\kappa_{i,n}$. For primes
$\mathfrak q_1,\mathfrak q_2$, the product
$R^{\sh}_{\mathfrak q_1}\times R^{\sh}_{\mathfrak q_2}$ carries the analogous
structure, generated by the diagonal images of $\iota_{i,n}$ and
$\kappa_{i,n}$.
\end{definition}

\begin{lemma}[Universal models]\label{lem:poly-models}
Let $R\in\{P,\widetilde P\}$.
\begin{enumerate}
\item The ideals $Q_0$, $J_1$ and $J_2$ are prime. For every prime
  $\mathfrak q\supseteq Q_0$, the universal model $R^{\sh}_{\mathfrak q}$ is
  a collided model of $\mathbb T$ satisfying \textup{(V$'$)} and the
  torsion-free Horn axioms.
\item If $\mathfrak q_1,\mathfrak q_2$ are primes with
  $\mathfrak q_i\supseteq J_i$ and $\iota_{3-i,m}\notin\mathfrak q_i$ for all
  $m$, then $R^{\sh}_{\mathfrak q_1}\times R^{\sh}_{\mathfrak q_2}$ is a
  separated model of $\mathbb T$ satisfying \textup{(V$'$)} and the
  torsion-free Horn axioms.
\item Every collided model $A$ receives a local homomorphism of models
  $P^{\sh}_{\mathfrak q}\to A$ for some prime $\mathfrak q\supseteq Q_0$.
  Every separated model $N$ receives a homomorphism of models
  $P^{\sh}_{\mathfrak q_1}\times P^{\sh}_{\mathfrak q_2}\to N$ with
  $\mathfrak q_1,\mathfrak q_2$ as in~(2).
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $R/Q_0$ and $R/J_i$ are polynomial rings, or Laurent polynomial
extensions of them, over $\Z[1/23]$, hence domains. The ring $R$ and every
$R/\iota_{i,n}R$ are of the same kind, hence regular, so $R_{\mathfrak q}$ and
$(R/\iota_{i,n}R)_{\mathfrak q}$ are regular local rings. By
Lemma~\ref{lem:sh}(1),(2), $R^{\sh}_{\mathfrak q}$ is a regular local ring,
hence a domain, and
$R^{\sh}_{\mathfrak q}/\iota_{i,n}\cong(R/\iota_{i,n}R)^{\sh}_{\mathfrak q}$
is a domain as well. The monomials $\iota_{i,n}$ and $\kappa_{i,n}$ are nonzero
in $R$, and $R\to R^{\sh}_{\mathfrak q}$ is injective, so they are
non-zero-divisors; this gives (P). (T) follows from
$\kappa_{i,n+1}=\iota_{i,n}\kappa_{i,n}$. All marks lie in the maximal ideal
since $\iota_{i,n}\in\mathfrak q$, so the converse part of
Proposition~\ref{prop:classification} gives (L), (X) and (H), and the
quotients just computed give \textup{(V$'$)}. Finally
$R^{\sh}_{\mathfrak q}$ is flat over the torsion-free ring $R_{\mathfrak q}$,
hence torsion-free over $\Z[1/23]$.
(2) The same argument applies to each factor. On the factor
$R^{\sh}_{\mathfrak q_i}$ the marks of leg $i$ are proper, since
$\iota_{i,n}\in\mathfrak q_i$, and those of leg $3-i$ are units, since
$\iota_{3-i,m}\notin\mathfrak q_i$. The diagonal generators are
non-zero-divisors because both factors are domains. Now apply the converse
part of Proposition~\ref{prop:classification}.
(3) Let $A$ be collided. Choose $\xi_{i,n}\in\mu^A_{i,n}$ and
$k_i\in\tau^A_{i,a}$, and let $\varphi\colon P\to A$ send
$\iota_{i,n}\mapsto\xi_{i,n}$ and $\kappa_i\mapsto k_i$. By (T),
$\varphi(\kappa_{i,n})=k_i\prod_{a\le m<n}\xi_{i,m}$ lies in $\tau^A_{i,n}$. The
prime $\mathfrak q=\varphi^{-1}(\fm_A)$ contains $Q_0$, as all marks lie in
$\fm_A$. By Lemma~\ref{lem:sh}(3), the local homomorphism
$P_{\mathfrak q}\to A$ extends to a local homomorphism
$\alpha\colon P^{\sh}_{\mathfrak q}\to A$, which is a homomorphism of models
by Lemma~\ref{lem:hom}(2). For a separated $N\cong N_1\times N_2$, define
$\varphi\colon P\to N$ in the same way and let $\varphi_k$ be its
composite with the projection to $N_k$. Put
$\mathfrak q_k=\varphi_k^{-1}(\fm_{N_k})$. By
Proposition~\ref{prop:classification}, $\varphi_k(\iota_{k,n})\in\fm_{N_k}$
and $\varphi_k(\iota_{3-k,m})\in N_k^\times$, so $\mathfrak q_k\supseteq J_k$
and $\iota_{3-k,m}\notin\mathfrak q_k$. The product of the local extensions
$P^{\sh}_{\mathfrak q_k}\to N_k$ maps the diagonal generators to
$\varphi(\iota_{i,n})$ and $\varphi(\kappa_{i,n})$, so it is a homomorphism of
models by Lemma~\ref{lem:hom}(2).
\end{proof}

\begin{example}[A collided model of the full tower theory]\label{ex:tower-model}
For $N\ge1$ let
$R_N=\Z[1/23][\kappa_{1,-N},\kappa_{2,-N},\iota_{i,n}\ (i\in\{1,2\},\,|n|\le N)]$,
with transition maps $R_N\to R_{N+1}$ given by
$\kappa_{i,-N}\mapsto\iota_{i,-N-1}\kappa_{i,-N-1}$, and set
\[
  R_{\Z} \;=\; \varinjlim_N R_N
  \;\cong\; \Z[1/23]\bigl[\iota_{i,n},\kappa_{i,n}\ (n\in\Z)\bigr]
  \big/(\kappa_{i,n+1}-\iota_{i,n}\kappa_{i,n}).
\]
Let $Q$ be the ideal generated by all $\iota_{i,n}$ and $\kappa_{i,n}$, so that
$R_{\Z}/Q=\Z[1/23]$, and let $M_0=(R_{\Z})^{\sh}_Q$, with
$\mu_{i,n}=M_0^\times\iota_{i,n}$ and $\tau_{i,n}=M_0^\times\kappa_{i,n}$.
Then $M_0$ is a collided model of $\mathbb T^{\Z}_{\mathrm{BD}}$ satisfying
\textup{(V$'$)} and the torsion-free Horn axioms. Indeed, the transition maps
are injective: they send variables to distinct variables, except
$\kappa_{i,-N}$, which goes to a product of two new variables. The same holds
modulo $\iota_{i,n}$ for $N\ge|n|$. So $R_{\Z}$ and every $R_{\Z}/\iota_{i,n}$
are filtered colimits of polynomial rings along injective maps, hence normal
domains, torsion-free over $\Z[1/23]$. By Lemma~\ref{lem:sh}(1),(2), $M_0$ and
every $M_0/\iota_{i,n}M_0$ are normal domains. The remaining axioms are
checked as in Lemma~\ref{lem:poly-models}(1), window by window.
\end{example}

\begin{proposition}[Connectedness]\label{prop:connected}
Let $\mathbb T$ be $\mathbb T_{\mathrm{BD}}$ or $\mathbb T^F_{\mathrm{BD}}$,
with or without \textup{(V$'$)} and the torsion-free Horn axioms. Every model
of $\mathbb T$ is joined to the universal model $B=P^{\sh}_{Q_0}$ by a
zig-zag of homomorphisms of models. Consequently $\sG$, every $\sG^F$ and
$\sG^{\Z}$, also with the torsion-free Horn axioms, are connected:
nondegenerate, and with $0$ and $1$ as the only complemented subobjects
of~$1$.
\end{proposition}

\begin{proof}
Let $C_0=P^{\sh}_{J_1}\times P^{\sh}_{J_2}$, a separated model by
Lemma~\ref{lem:poly-models}(2). Since $J_i\subseteq Q_0$,
Lemma~\ref{lem:sh}(5) gives $P$-algebra maps $B\to P^{\sh}_{J_i}$, whose
product $B\to C_0$ is a homomorphism of models, since it fixes the
generators. If $A$ is collided, Lemma~\ref{lem:poly-models}(3) gives
$P^{\sh}_{\mathfrak q}\to A$ with $\mathfrak q\supseteq Q_0$, and
Lemma~\ref{lem:sh}(5) gives a cospecialization
$P^{\sh}_{\mathfrak q}\to B$, again a homomorphism. If $N$ is separated,
Lemma~\ref{lem:poly-models}(3) gives
$D=P^{\sh}_{\mathfrak q_1}\times P^{\sh}_{\mathfrak q_2}\to N$, and
cospecializations along $J_i\subseteq\mathfrak q_i$ give $D\to C_0$. So
every model is joined to $B$.

A complemented subobject of $1$ has the form $\llbracket\varepsilon\rrbracket$
with complement $\llbracket\varepsilon'\rrbracket$, where $\varepsilon$ and
$\varepsilon'$ are coherent sentences (Lemma~\ref{lem:topos}(3)). Both are
preserved by homomorphisms, and every model satisfies exactly one of them.
So along a zig-zag the truth value of $\varepsilon$ is constant. By the first
part and Lemma~\ref{lem:topos}(2), $\llbracket\varepsilon\rrbracket$ is $0$
or~$1$, and the topos is nondegenerate since $B$ is a model. For $\sG^{\Z}$,
the sentences $\varepsilon,\varepsilon'$ and the provable sequents
$\varepsilon\wedge\varepsilon'\vdash\bot$ and
$\top\vdash\varepsilon\vee\varepsilon'$ involve finitely many symbols and
axioms, so they live in some window theory $\mathbb T^F_{\mathrm{BD}}$. There,
$\varepsilon$ is provable or refutable, hence also in
$\mathbb T^{\Z}_{\mathrm{BD}}$; and $\sG^{\Z}$ is nondegenerate by
Example~\ref{ex:tower-model}.
\end{proof}

\section{Proof of Theorem~\ref{thm:A}}\label{sec:cover-ext}

\emph{Strategy.} Direct extension of a cover from $U_{\sep}$ to a collided
model can fail at native shared-prime tower points, which need not admit a
homomorphism to a separated model (this motivates the detour; it is not
used). We sidestep this in three steps:
(1) the universal models of Lemma~\ref{lem:poly-models} have nonempty and
connected separation links; (2) pull back sections along any homomorphism
from a universal model to $A$, and check independence of all choices;
(3) upgrade this natural pointwise family to a coherent global section,
using ultraproducts and a homomorphism-preservation argument.

Throughout Sections~\ref{sec:links}--\ref{sec:glue}, $\mathbb T$ is
$\mathbb T_{\mathrm{BD}}$ or a window theory $\mathbb T^F_{\mathrm{BD}}$,
with \textup{(V$'$)} and with or without the torsion-free Horn axioms, and
$\sT_{\mathbb T}=\Set[\mathbb T]$. A \emph{separation} of a model $M$ is a
homomorphism $\sigma\colon M\to N$ to a separated model.

\begin{lemma}[Reduction]\label{lem:reduction}
Let $H\in\FLC(\sT_{\mathbb T})$.
\begin{enumerate}
\item There are coherent formulas $\varphi_1(\vec x_1),\dots,\varphi_m(\vec x_m)$
  with $\top\vdash_{\mathbb T}\bigvee_k\exists\vec x_k\,\varphi_k$, and
  isomorphisms $t_k\colon H\times U_k\to\underline{n_k}\times U_k$ over
  $U_k=\llbracket\varphi_k\rrbracket$. For a model $A$ and
  $\vec a\in\varphi_k(A)$ write
  $t_{k,(A,\vec a)}\colon H(A)\to\{1,\dots,n_k\}$ for the stalk of $t_k$ at
  $\vec a$.
\item For a homomorphism $h\colon A\to B$ and $\vec a\in\varphi_k(A)$,
  $t_{k,(B,h(\vec a))}\circ H(h)=t_{k,(A,\vec a)}$. In particular $H(h)$ is
  bijective.
\item The functor $j^*$ is fully faithful if and only if, for every
  $H\in\FLC(\sT_{\mathbb T})$, the restriction
  $\Gamma(\sT_{\mathbb T},H)\to\Gamma(U_{\sep},j^*H)$ is surjective; this
  map is always injective.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The objects $\llbracket\varphi\rrbracket$ generate, so a trivializing
epimorphic family can be refined to one of this form, and since $1$ is
compact finitely many members suffice. (2) Apply Lemma~\ref{lem:topos}(1) to
$t_k$; on the constant object $\underline{n_k}$ the maps $\underline{n_k}(h)$
are identities. (3) Hom sets are global sections of internal Homs; the
internal Hom of two objects of $\FLC$ is in $\FLC$, and $j^*$ preserves it.
For injectivity, the equalizer $E\subseteq1$ of two sections is
complemented, since $H$ is locally constant with finite stalks, hence
decidable. By Proposition~\ref{prop:connected}, $E$ is $0$ or $1$. If the two
sections agree on $U_{\sep}$, then $E$ contains $U_{\sep}$, which is nonzero
because $C_0$ is a separated model; so $E=1$.
\end{proof}

Fix $H\in\FLC(\sT_{\mathbb T})$ with data as in Lemma~\ref{lem:reduction}, and
$s\in\Gamma(U_{\sep},j^*H)$. For a separated model $N$ write
$s_N\in H(N)$ for the stalk of $s$; by Lemma~\ref{lem:topos}(1),(4),
$H(g)(s_N)=s_{N'}$ for every homomorphism $g\colon N\to N'$ of separated
models.

\subsection{Separation links of universal models}\label{sec:links}

\begin{lemma}[Separation links]\label{lem:links}
Let $M=R^{\sh}_{\mathfrak q}$ be a universal model ($R\in\{P,\widetilde P\}$,
$\mathfrak q\supseteq Q_0$). Then $M$ has a separation, and for any two
separations $\sigma\colon M\to N$ and $\sigma'\colon M\to N'$,
\[
  H(\sigma)^{-1}(s_N)\;=\;H(\sigma')^{-1}(s_{N'}).
\]
Write $s_M\in H(M)$ for this element. If $c\colon M\to M'$ is a homomorphism
between universal models, then $H(c)(s_M)=s_{M'}$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:sh}(2), $M/J_iM\cong(R/J_i)^{\sh}_{\mathfrak q}$, a domain
by Lemma~\ref{lem:sh}(1) since $R/J_i$ is regular; so $J_iM$ is prime, and
$J_iM\cap R=J_i$ by faithful flatness. By Lemma~\ref{lem:sh}(4),
$C_i:=M^{\sh}_{J_iM}$ is isomorphic to $R^{\sh}_{J_i}$ as an $R$-algebra.
Hence $C=C_1\times C_2$ is a separated model by
Lemma~\ref{lem:poly-models}(2), and the canonical map
$\sigma_{\mathrm{can}}\colon M\to C$ is a separation, being an $R$-algebra
map.

Let $h=(h_1,h_2)\colon M\to N\cong N_1\times N_2$ be any separation, with the
decomposition of Proposition~\ref{prop:classification}. Put
$Q_k=h_k^{-1}(\fm_{N_k})$ and $\mathfrak q_k=Q_k\cap R$. By
Lemma~\ref{lem:hom}(2), $h(\iota_{i,n})$ generates $I^N_{i,n}$, so
Proposition~\ref{prop:classification} gives $h_k(\iota_{k,n})\in\fm_{N_k}$ and
$h_k(\iota_{3-k,m})\in N_k^\times$. Thus $J_kM\subseteq Q_k$ and
$\iota_{3-k,m}\notin\mathfrak q_k$. This is the point where the placement
of \emph{all} marks of each leg on one factor is used. By
Lemma~\ref{lem:sh}(3), $h_k$ factors as $M\to D_k:=M^{\sh}_{Q_k}\to N_k$, the
second map $d_k$ being local. By Lemma~\ref{lem:sh}(4), $D_k\cong R^{\sh}_{\mathfrak q_k}$
as $R$-algebras, so $D=D_1\times D_2$ is a separated model
(Lemma~\ref{lem:poly-models}(2)). The structure map $\varepsilon\colon M\to D$
and $d=d_1\times d_2\colon D\to N$ are homomorphisms of models
(Lemma~\ref{lem:hom}(2)), and $d\circ\varepsilon=h$. By Lemma~\ref{lem:sh}(5),
applied to $M$ and $J_kM\subseteq Q_k$, there are $M$-algebra maps
$c_k\colon D_k\to C_k$, and $c=c_1\times c_2$ satisfies
$c\circ\varepsilon=\sigma_{\mathrm{can}}$, since an $M$-algebra map composed
with the structure map is the structure map. Since $s$ is natural on
separated models, $H(d)(s_D)=s_N$ and $H(c)(s_D)=s_C$. Using
Lemma~\ref{lem:reduction}(2),
\begin{align*}
  H(h)^{-1}(s_N)&=H(\varepsilon)^{-1}H(d)^{-1}(s_N)=H(\varepsilon)^{-1}(s_D)\\
  &=H(\varepsilon)^{-1}H(c)^{-1}(s_C)=H(\sigma_{\mathrm{can}})^{-1}(s_C).
\end{align*}
For the last claim, if $\sigma'$ is a separation of $M'$, then
$\sigma'\circ c$ is a separation of $M$, so
$H(c)(s_M)=H(c)H(\sigma'c)^{-1}(s_{N'})=H(\sigma')^{-1}(s_{N'})=s_{M'}$.
\end{proof}

\subsection{Pointwise extension}\label{sec:pointwise}

\begin{lemma}[Independence of the universal source]\label{lem:independence}
Let $A$ be a collided model, $\mathfrak q_1,\mathfrak q_2\supseteq Q_0$ primes
of $P$, $M_j=P^{\sh}_{\mathfrak q_j}$, and $\beta_j\colon M_j\to A$
homomorphisms of models ($j=1,2$). Then
$H(\beta_1)(s_{M_1})=H(\beta_2)(s_{M_2})$.
\end{lemma}

\begin{proof}
\emph{Reduction to local $\beta_j$.} The prime $\mathfrak P_j=\beta_j^{-1}(\fm_A)$
of $M_j$ contains all $\iota_{i,n}$, so $\mathfrak q'_j=\mathfrak P_j\cap P\supseteq Q_0$.
By Lemma~\ref{lem:sh}(3), $\beta_j=\beta'_j\circ c_j$, where
$c_j\colon M_j\to M'_j:=(M_j)^{\sh}_{\mathfrak P_j}$ is the canonical map and
$\beta'_j$ is local. By Lemma~\ref{lem:sh}(4), $M'_j\cong P^{\sh}_{\mathfrak q'_j}$
as $P$-algebras, so $M'_j$ is a universal model and $c_j$ and $\beta'_j$ are
homomorphisms of models. By Lemma~\ref{lem:links}, which is invariant under isomorphism of models
and so applies to $M'_j$, we get $H(c_j)(s_{M_j})=s_{M'_j}$,
hence $H(\beta_j)(s_{M_j})=H(\beta'_j)(s_{M'_j})$. So we may assume that
$\beta_j$ is local; then $\mathfrak q_j=\varphi_j^{-1}(\fm_A)$, where
$\varphi_j=\beta_j|_P$.

\emph{Local case.} By Lemma~\ref{lem:hom}, $\varphi_1(\iota_{i,n})$ and
$\varphi_2(\iota_{i,n})$ generate $I^A_{i,n}$, and $\varphi_1(\kappa_i)$ and
$\varphi_2(\kappa_i)$ generate $K^A_{i,a}$; so there are units with
$\varphi_2(\iota_{i,n})=u_{i,n}\varphi_1(\iota_{i,n})$ and
$\varphi_2(\kappa_i)=v_i\varphi_1(\kappa_i)$. Let
$\psi\colon\widetilde P\to A$ extend $\varphi_1$ by $U_{i,n}\mapsto u_{i,n}$ and
$V_i\mapsto v_i$, put $\widetilde{\mathfrak q}=\psi^{-1}(\fm_A)\supseteq Q_0$, and
let $\gamma\colon\widetilde M=\widetilde P^{\sh}_{\widetilde{\mathfrak q}}\to A$
be a local extension (Lemma~\ref{lem:sh}(3)); it is a homomorphism of models.
Let $b_1\colon P\to\widetilde P$ be the inclusion and $b_2$ the map
$\iota_{i,n}\mapsto U_{i,n}\iota_{i,n}$, $\kappa_i\mapsto V_i\kappa_i$. Then
$\psi b_j=\varphi_j$, so $b_j^{-1}(\widetilde{\mathfrak q})=\mathfrak q_j$, and
$b_j$ extends to a local homomorphism $b_j^{\sh}\colon M_j\to\widetilde M$.
This is a homomorphism of models, because $b_j$ maps $\iota_{i,n}$ and
$\kappa_{i,n}$ to unit multiples of $\iota_{i,n}$ and $\kappa_{i,n}$. The local
maps $\gamma\circ b_j^{\sh}$ and $\beta_j$ agree on $P_{\mathfrak q_j}$, so by
Lemma~\ref{lem:sh}(3), $\beta_j=\gamma\circ b_j^{\sh}\circ g_j$ for a
$P_{\mathfrak q_j}$-automorphism $g_j$ of $M_j$; this replaces the Galois
element of version~2. Since $g_j$ fixes the generators, it is an
automorphism of models. By Lemma~\ref{lem:links}, $H(g_j)(s_{M_j})=s_{M_j}$
and $H(b^{\sh}_j)(s_{M_j})=s_{\widetilde M}$. Hence
$H(\beta_j)(s_{M_j})=H(\gamma)(s_{\widetilde M})$ for $j=1,2$.
\end{proof}

For a collided model $A$ choose a homomorphism $\alpha\colon M\to A$ from a
universal model $M=P^{\sh}_{\mathfrak q}$ (Lemma~\ref{lem:poly-models}(3)), and
put $s_A=H(\alpha)(s_M)$. For a separated model $N$, $s_N$ is the stalk of
$s$. Tails are part of the data: $\alpha$ sends the tail generators
$\kappa_{i,n}$ to tail generators of $A$.

\begin{proposition}[Well-definedness and naturality]\label{prop:pointwise}
The element $s_A$ does not depend on the choice of $\alpha$, and
$H(f)(s_A)=s_B$ for every homomorphism $f\colon A\to B$ of models of
$\mathbb T$. For universal models, $s_M$ agrees with Lemma~\ref{lem:links}.
\end{proposition}

\begin{proof}
Independence is Lemma~\ref{lem:independence}, and $\alpha=\id$ gives the last
claim. Let $f\colon A\to B$. If $A$ and $B$ are collided, $f\circ\alpha$ is
a homomorphism from a universal model to $B$, so
$s_B=H(f\alpha)(s_M)=H(f)(s_A)$. If $A$ is collided and $B$ separated,
$f\circ\alpha$ is a separation of $M$, so
$H(f\alpha)(s_M)=s_B$ by Lemma~\ref{lem:links}. If both are separated,
naturality is that of the section $s$. There are no homomorphisms from
separated to collided models (Corollary~\ref{cor:sep}(3)).
\end{proof}

\subsection{From the pointwise family to a section}\label{sec:glue}

By Lemma~\ref{lem:topos}(3) we may describe the data of
Lemma~\ref{lem:reduction} by coherent formulas.
\begin{itemize}
\item For $k,l\le m$ and each bijection
  $g\colon\{1,\dots,n_l\}\to\{1,\dots,n_k\}$, there is a coherent formula
  $\gamma^{kl}_g(\vec x_k,\vec x_l)$, these formulas partitioning
  $\varphi_k\wedge\varphi_l$, such that $t_{k,(A,\vec a)}=g\circ t_{l,(A,\vec a')}$
  whenever $A\models\gamma^{kl}_g(\vec a,\vec a')$. These are the fibres of
  $t_k\circ t_l^{-1}$ over $U_k\times U_l$.
\item For each $k$ and $r\le n_k$, there is a coherent formula
  $\rho^k_r(\vec x_k)$, these formulas partitioning
  $\varphi_k\wedge\sigma_{\sep}$, such that for a separated $N$ and
  $\vec b\in\varphi_k(N)$ we have $t_{k,(N,\vec b)}(s_N)=r$ if and only if
  $N\models\rho^k_r(\vec b)$. These are the fibres of $t_k\circ s$ over
  $U_k\wedge U_{\sep}$.
\end{itemize}
Here $\sigma_{\sep}$ is $\sigma^F_{\sep}$, or $\sigma_{0,0}$ for
$\mathbb T_{\mathrm{BD}}$. For each $k$, let $L_k$ be $\Sigma$ with new
constants $\vec c_k$, and $\mathbb T_k=\mathbb T\cup\{\top\vdash\varphi_k(\vec c_k)\}$.
A model of $\mathbb T_k$ is a pair $(A,\vec a)$ with $\vec a\in\varphi_k(A)$,
and homomorphisms of such pairs preserve the tuples. For $r\le n_k$ let
\[
  \mathcal C_{k,r}\;=\;\bigl\{(A,\vec a)\in\Mod(\mathbb T_k):
  t_{k,(A,\vec a)}(s_A)=r\bigr\}.
\]

\begin{lemma}[Ultraproducts]\label{lem:ultra}
Each $\mathcal C_{k,r}$ is closed under ultraproducts.
\end{lemma}

\begin{proof}
Let $(A_j,\vec a_j)\in\mathcal C_{k,r}$ for $j\in I$, let $\cU$ be an
ultrafilter on $I$, and put $A=\prod_\cU A_j$ and $\vec a=[\vec a_j]$. By
Łoś's theorem $(A,\vec a)\models\mathbb T_k$. Since $\sigma_{\sep}$ is
first-order, either $\cU$-almost all $A_j$ are separated, and then so is $A$,
or $\cU$-almost all are collided, and then so is $A$. Changing the family on
a $\cU$-null set does not change the ultraproduct.

\emph{Separated case.} For almost all $j$, $A_j\models\rho^k_r(\vec a_j)$, so
$A\models\rho^k_r(\vec a)$ and $t_{k,(A,\vec a)}(s_A)=r$.

\emph{Collided case.} Assume all $A_j$ are collided. Choose homomorphisms
$\beta_j\colon M_j\to A_j$ from universal models and separations
$\sigma_j\colon M_j\to N_j$ (Lemmas~\ref{lem:poly-models}(3)
and~\ref{lem:links}). Put $M=\prod_\cU M_j$, $N=\prod_\cU N_j$,
$\beta=\prod_\cU\beta_j\colon M\to A$ and
$\sigma=\prod_\cU\sigma_j\colon M\to N$. These are models and homomorphisms,
with $M$ collided and $N$ separated. As $M\models\bigvee_l\exists\vec x_l\varphi_l$,
there are $l$ and $\vec m=[\vec m_j]\in\varphi_l(M)$; we may assume
$\vec m_j\in\varphi_l(M_j)$ for all $j$. By Proposition~\ref{prop:pointwise}
and Lemma~\ref{lem:reduction}(2), applied to $\beta$ and $\sigma$ and to each
$\beta_j$ and $\sigma_j$,
\begin{gather*}
  t_{l,(A,\beta\vec m)}(s_A)=t_{l,(M,\vec m)}(s_M)=t_{l,(N,\sigma\vec m)}(s_N),\\
  t_{l,(A_j,\beta_j\vec m_j)}(s_{A_j})=t_{l,(N_j,\sigma_j\vec m_j)}(s_{N_j}).
\end{gather*}
Let $g_j$ be the bijection with $A_j\models\gamma^{kl}_{g_j}(\vec a_j,\beta_j\vec m_j)$,
and $r'_j$ the index with $N_j\models\rho^l_{r'_j}(\sigma_j\vec m_j)$. Then
$r=t_{k,(A_j,\vec a_j)}(s_{A_j})=g_j(r'_j)$. As there are finitely many
possibilities, $g_j=g$ and $r'_j=r'$ for $\cU$-almost all $j$, with
$g(r')=r$. By Łoś, $A\models\gamma^{kl}_g(\vec a,\beta\vec m)$ and
$N\models\rho^l_{r'}(\sigma\vec m)$, because $\beta\vec m=[\beta_j\vec m_j]$
and $\sigma\vec m=[\sigma_j\vec m_j]$. Hence
$t_{k,(A,\vec a)}(s_A)=g\bigl(t_{l,(A,\beta\vec m)}(s_A)\bigr)
=g\bigl(t_{l,(N,\sigma\vec m)}(s_N)\bigr)=g(r')=r$.
\end{proof}

The next lemma combines the definability of a class closed, together with its
complement, under ultraproducts with the homomorphism preservation theorem
relative to a theory (Łoś--Lyndon--Tarski; see \cite{CK}, \cite{Hod}). In
general, closure of a class and its complement under ultraproducts and
isomorphism yields finite axiomatizability only together with closure under
elementary equivalence, which requires the Keisler--Shelah theorem. Here
closure under elementary equivalence follows directly from closure under
homomorphisms, so we give the short self-contained proof.

\begin{lemma}[Definability by a coherent formula]\label{lem:definable}
Let $L'$ be a first-order language, $\mathbb T'$ an $L'$-theory, and
$\mathcal C\subseteq\Mod(\mathbb T')$ closed under isomorphism. Assume that
$\mathcal C$ and $\mathcal C^c=\Mod(\mathbb T')\setminus\mathcal C$ are both
closed under ultraproducts and under homomorphisms between models of
$\mathbb T'$. Then there is a positive existential $L'$-sentence $\theta$ with
$\mathcal C=\{A\in\Mod(\mathbb T'):A\models\theta\}$.
\end{lemma}

\begin{proof}
If $\mathcal C$ or $\mathcal C^c$ is empty, take $\theta=\bot$ or $\top$. For
a structure $A$ let $\mathrm{pe}(A)$ be the set of positive existential
sentences true in $A$.

\emph{Step 1: if $A\in\mathcal C$, $B\in\Mod(\mathbb T')$ and
$\mathrm{pe}(A)\subseteq\mathrm{pe}(B)$, then $B\in\mathcal C$.} With
constants for the elements of $A$ and of $B$, the atomic sentences true in $A$
together with the elementary diagram of $B$ are finitely satisfiable: a finite
part of the former is $\delta(\vec a)$, and $\exists\vec y\,\delta(\vec y)$
lies in $\mathrm{pe}(A)\subseteq\mathrm{pe}(B)$. A model gives an elementary
extension $B'\succeq B$ and a homomorphism $A\to B'$. Now $B'\models\mathbb T'$,
so $B'\in\mathcal C$; and if $B$ were in $\mathcal C^c$, the homomorphism
$B\to B'$ would put $B'$ in $\mathcal C^c$.

\emph{Step 2: for every $B\in\mathcal C^c$ there is a positive existential
$\theta_B$ that is true in all members of $\mathcal C$ and false in $B$.} Let
$\Sigma_B$ be the set of negations of positive existential sentences false in
$B$. If every finite $\Sigma_0\subseteq\Sigma_B$ held in some
$A_{\Sigma_0}\in\mathcal C$, an ultraproduct of these over an ultrafilter on
the finite subsets of $\Sigma_B$ containing every
$\{\Sigma_0:\Sigma_0\supseteq\Sigma_1\}$ would lie in $\mathcal C$ and satisfy
$\Sigma_B$. So its $\mathrm{pe}$ would lie in $\mathrm{pe}(B)$, and
$B\in\mathcal C$ by Step~1, a contradiction. So some
$\{\neg\theta_1,\dots,\neg\theta_r\}\subseteq\Sigma_B$ has no model in
$\mathcal C$, and $\theta_B=\theta_1\vee\dots\vee\theta_r$ works.

\emph{Step 3.} Let $\Theta=\{\theta_B:B\in\mathcal C^c\}$, a set. If every
finite conjunction of members of $\Theta$ held in some member of
$\mathcal C^c$, an ultraproduct as in Step~2 would give $A\in\mathcal C^c$
satisfying all of $\Theta$, in particular $\theta_A$, a contradiction. Hence
$\theta=\theta_{B_1}\wedge\dots\wedge\theta_{B_s}$, for suitable
$B_1,\dots,B_s$, is false in every member of $\mathcal C^c$ and true in every
member of $\mathcal C$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A} for $\mathbb T_{\mathrm{BD}}$ and windows]
By Lemma~\ref{lem:reduction}(3), it suffices to find
$\tilde s\in\Gamma(\sT_{\mathbb T},H)$ with $j^*\tilde s=s$. Fix $k$. The
classes $\mathcal C_{k,r}$, $r\le n_k$, partition $\Mod(\mathbb T_k)$. They
are closed under isomorphism and under homomorphisms of models of
$\mathbb T_k$, because for $h\colon(A,\vec a)\to(B,\vec b)$
Proposition~\ref{prop:pointwise} and Lemma~\ref{lem:reduction}(2) give
$t_{k,(B,\vec b)}(s_B)=t_{k,(B,\vec b)}(H(h)s_A)=t_{k,(A,\vec a)}(s_A)$. They
are closed under ultraproducts by Lemma~\ref{lem:ultra}. The complement of
$\mathcal C_{k,r}$ is the union of the finitely many $\mathcal C_{k,r'}$ with
$r'\neq r$, so it is closed under homomorphisms and ultraproducts, since an
ultrafilter concentrates on one of them. Lemma~\ref{lem:definable} gives
coherent formulas $\theta_{k,r}(\vec x_k)$ such that, for every model $A$ and
$\vec a\in\varphi_k(A)$,
\[
  t_{k,(A,\vec a)}(s_A)=r\iff A\models\theta_{k,r}(\vec a).
\]
So the coherent sequents $\varphi_k\vdash\bigvee_r\theta_{k,r}$ and
$\varphi_k\wedge\theta_{k,r}\wedge\theta_{k,r'}\vdash\bot$ ($r\neq r'$) hold
in all models, hence are provable (Lemma~\ref{lem:topos}(2)), and the
subobjects $V_{k,r}=\llbracket\varphi_k\wedge\theta_{k,r}\rrbracket$ partition
$U_k$. Let $\tilde s_k\colon U_k\to H$ be the map that, on $V_{k,r}$, is
$(r,\id)$ into $\underline{n_k}\times U_k$, followed by $t_k^{-1}$ and the
projection to $H$. Its stalk at $(A,\vec a)$ is $s_A$. Hence the restrictions
of $\tilde s_k$ and $\tilde s_l$ to $U_k\times U_l$ agree on all stalks, so
they are equal (Lemma~\ref{lem:topos}(2)). Since $\coprod_kU_k\to1$ is an
epimorphism, and epimorphisms in a topos are effective, the $\tilde s_k$ glue
to $\tilde s\colon1\to H$, with stalk $s_A$ at every model $A$. Finally
$j^*\tilde s$ and $s$ have the same stalks at all separated models, so they
agree, by Lemma~\ref{lem:topos}(2),(4) for the coherent topos $U_{\sep}$.
\end{proof}

\subsection{The full tower}\label{sec:tower}

\begin{lemma}[Descent to a window]\label{lem:descent}
For windows $F\subseteq F'$ let $\pi_F\colon\sG^{\Z}\to\sG^F$ and
$\pi_{F,F'}\colon\sG^{F'}\to\sG^F$ be the geometric morphisms of
Lemma~\ref{lem:topos}(5).
\begin{enumerate}
\item For every $H\in\FLC(\sG^{\Z})$ there are a window $F$ and
  $H_F\in\FLC(\sG^F)$ with $\pi_F^*H_F\cong H$.
\item Let $H_F\in\FLC(\sG^F)$ and let $V$ be a coherent subterminal object of
  $\sG^F$. Every section of $\pi_F^*H_F$ over $\pi_F^*V$ is the pullback of a
  section of $\pi_{F,F'}^*H_F$ over $\pi_{F,F'}^*V$, for some window
  $F'\supseteq F$. Two sections of $H_F$ over $V$ whose pullbacks to
  $\sG^{\Z}$ agree have agreeing pullbacks to $\sG^{F'}$ for some window
  $F'\supseteq F$.
\end{enumerate}
\end{lemma}

\begin{proof}
A coherent sequent provable in $\mathbb T^{\Z}_{\mathrm{BD}}$ involves finitely
many symbols and is derived from finitely many axioms. All of them belong to
one window theory, and then to every larger one, since windows are directed.
(1) Take data for $H$ as in Lemma~\ref{lem:reduction}(1) and the formulas
$\gamma^{kl}_g$ of Section~\ref{sec:glue}. Then $H$ is determined up to
isomorphism by these finitely many formulas, by the provable sequents saying
that $\bigvee_k\exists\vec x_k\varphi_k$ holds and that the $\gamma^{kl}_g$
partition $\varphi_k\wedge\varphi_l$, and by the cocycle sequents
$\gamma^{kl}_g\wedge\gamma^{lp}_{g'}\vdash\gamma^{kp}_{gg'}$. This is descent
along the epimorphism $\coprod_kU_k\to1$. Choose $F$ containing all symbols
involved and so that all these sequents are provable in
$\mathbb T^F_{\mathrm{BD}}$. The same data define $H_F\in\FLC(\sG^F)$, and
$\pi_F^*H_F\cong H$, since $\pi_F^*$ is exact and preserves the objects
$\llbracket\varphi\rrbracket$. (2) A section over $\pi_F^*V$ is given by
coherent formulas $\rho^k_r$ that partition $V\wedge\varphi_k$ and are
compatible with the $\gamma^{kl}_g$, as in Section~\ref{sec:glue}. These are
finitely many formulas and provable sequents, which live in some
$\mathbb T^{F'}_{\mathrm{BD}}$. Equality of two sections is again expressed
by finitely many provable sequents.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A} for $\mathbb T^{\Z}_{\mathrm{BD}}$]
As in Lemma~\ref{lem:reduction}(3), it suffices to show that
$\Gamma(\sG^{\Z},H)\to\Gamma(U^{\Z}_{\sep},j^*H)$ is bijective for every
$H\in\FLC(\sG^{\Z})$. By Lemma~\ref{lem:descent}(1), $H\cong\pi_F^*H_F$, and
$U^{\Z}_{\sep}=\pi_F^*U^F_{\sep}$ by Corollary~\ref{cor:sep}(2). For
surjectivity, Lemma~\ref{lem:descent}(2) descends
$s\in\Gamma(U^{\Z}_{\sep},j^*H)$ to a section over
$\pi^*_{F,F'}U^F_{\sep}=U^{F'}_{\sep}$ (Corollary~\ref{cor:sep}(1)
applied in $\mathbb T^{F'}_{\mathrm{BD}}$); this extends to $\sG^{F'}$ by the
window case, and the pullback of the extension to $\sG^{\Z}$ restricts
to~$s$. For injectivity, two global sections of $H$ that agree on
$U^{\Z}_{\sep}$ descend to some $\sG^{F'}$, where they agree on
$U^{F'}_{\sep}$ by Lemma~\ref{lem:descent}(2), hence agree by the window case.
\end{proof}

\begin{remark}[Role of \textup{(V$'$)} and of the torsion-free axioms]\label{rem:Vprime}
\textup{(V$'$)} and the torsion-free Horn axioms enter the proof only in the
verification that universal models and the model $M_0$ satisfy them
(Lemma~\ref{lem:poly-models}, Example~\ref{ex:tower-model}). So the argument uses \textup{(V$'$)} only to check that the universal
models satisfy it. We state Theorem~\ref{thm:A} under \textup{(V$'$)}
because that is the theory of the programme, and we do not claim the case
without \textup{(V$'$)} here. Under the valuation axiom \textup{(V)}, which requires every
$A/I_{i,n}$ to be a valuation ring, the argument breaks down. For example,
if $|F|\ge2$, or if $\mathfrak q$ contains a prime number, then
$P^{\sh}_{\mathfrak q}/\iota_{1,a}$ is a regular local ring of dimension at
least $2$, hence not a valuation ring.
\end{remark}

\section{The lattice-grid stack: definition and open questions}\label{sec:rigidity}

\emph{Summary.} We define the lattice-grid stack over $\sG^{\Z}$ and its
strict commuting partial shifts. This part is a construction, not a theorem.
We then explain why the rigidity and comparison statements of the first
version are not established, and state them as a question.

Work over $\sG^{\Z}$ under \textup{(V$'$)} and the torsion-free Horn axioms
$px=0\vdash x=0$ ($p\neq 23$).

\begin{definition}[Lattice-grid and diagonal-chain stacks]\label{def:grid}
For any model $A\in\Mod(\mathbb T_{\mathrm{BD}}^{\Z})$, put
$\cE(A)=A_{\Q}[1/\cK(A)]$ (so $A\hookrightarrow\cE(A)$). Define
$\Sht^{\mathrm{grid}}_{r,(\mu_1,\mu_2)}(A)$ as the groupoid of tuples
$(\cV_{\cE},\{\cV_{m,n}\}_{m,n\in\Z})$ where $\cV_{\cE}\cong\cE(A)^r$, each
$\cV_{m,n}\subset\cV_{\cE}$ is a rank-$r$ projective $A$-lattice spanning
$\cV_{\cE}$, $\cV_{m,n}[1/I_{1,m}]=\cV_{m+1,n}[1/I_{1,m}]$ with relative
position bounded by $\mu_1$, and $\cV_{m,n}[1/I_{2,n}]=\cV_{m,n+1}[1/I_{2,n}]$
with relative position bounded by $\mu_2$. Reindexing
$(S_1\cV)_{m,n}=\cV_{m+1,n}$, $(S_2\cV)_{m,n}=\cV_{m,n+1}$ gives strict
commuting autoequivalences covering $S_1,S_2$, with no leg-order swap
indeterminacy. Let $\Sht^{\mathrm{BD}}_{r,(\mu_1,\mu_2)}(A)$ classify
diagonal chains $(\cV_{\cE},\{\cV_k\}_{k\in\Z})$ with
$\cV_k[1/I_{1,k}I_{2,k}]=\cV_{k+1}[1/I_{1,k}I_{2,k}]$, and let
$\pi(\{\cV_{m,n}\})=\{\cV_{k,k}\}$ be the diagonal restriction.
\end{definition}

The strictness of $S_1,S_2$ and the commutation $S_1S_2=S_2S_1$ hold by
construction, since both are reindexings of the grid. Nothing else about
$\Sht^{\mathrm{grid}}$ is claimed here; in particular we do not claim
representability.

\begin{remark}[What the first version did not establish]\label{rem:rigidity-gap}
The first version stated that $\Gamma(\sG^{\Z},\cA)=\Z[1/23]$, that every
global modification of a split-weight bundle is block upper-triangular, and
that $\pi$ is an equivalence on $U_{\sep}$ and on native tests away from the
collision loci. The arguments given do not support these claims:
\begin{enumerate}
\item The scaling argument computed invariants at one characteristic-$0$
  model only; passing from that model to all models of the tower theory,
  including separated models and models of positive residue characteristic,
  was asserted without proof.
\item The weight bookkeeping for line bundles was wrong. For the ideal
  sheaf $\cI_{i,n}\subset\cA$, a global section is a global section of $\cA$
  lying in $I_{i,n}(A)$ for every model $A$; since separated models have
  proper mark ideals, the constant sections do not qualify, so the stated
  value $\Z[1/23]$ for nonnegative exponents is not justified, and the
  upper-triangularity deduced from it is unproved.
\item The bound for diagonal chains does not determine separate bounds at
  the two legs: a step bounded by $\mu_1+\mu_2$ at $I_{1,k}I_{2,k}$ need not
  split into a $\mu_1$-step at $I_{1,k}$ and a $\mu_2$-step at $I_{2,k}$, so
  $\pi$ need not be essentially surjective onto chains bounded only by
  $\mu_1+\mu_2$. The freeness of the reflexive intersections over native
  tests was also not proved.
\end{enumerate}
\end{remark}

\begin{question}\label{q:rigidity}
Compute $\Gamma(\sG^{\Z},\cA)$ and the global sections of the line bundles
$\cK_{1,0}^{b_1}\cK_{2,0}^{b_2}\prod\cI_{i,n}^{a_{i,n}}$. Are global
modifications of split-weight bundles on $\sG^{\Z}$ triangular for a weight
order? With the diagonal-chain bound defined as ``bounded by $\mu_1$ at
$I_{1,k}$ and by $\mu_2$ at $I_{2,k}$'' on the separated locus, is $\pi$ an
equivalence over $U_{\sep}$, and what are its fibres over the collision loci?
\end{question}

\section{\texorpdfstring{$\Phi$}{Phi}-enrichment (Theorem~\ref{thm:C})}\label{sec:phi}

\emph{Roadmap.} Adding a global Frobenius ring automorphism $\Phi$ gives a
natural target for native $p$-adic tests, at the cost of breaking
connectedness. We construct an explicit characteristic-$0$ model with a
shift automorphism (Lemma~\ref{lem:R-Z}), prove the disconnectedness
surjection and the faithfulness of pullback, and then explain why the
extraction functor of the first version is not established.

Let $\mathbb T_{\mathrm{BD}}^{\Phi}$ be obtained from
$\mathbb T_{\mathrm{BD}}^{\Z}$ (with \textup{(V$'$)} and the torsion-free Horn
axioms) by adjoining a unary function symbol $\Phi$ and the coherent axioms
\begin{gather*}
  \Phi(x+y)=\Phi(x)+\Phi(y),\qquad \Phi(xy)=\Phi(x)\Phi(y),\qquad \Phi(1)=1,\\
  \Phi(x)=\Phi(y)\vdash x=y,\qquad \top\vdash\exists y\,\bigl(\Phi(y)=x\bigr),\\
  \mu_{i,n}(x)\vdash\mu_{i,n+1}(\Phi(x)),\qquad
  \tau_{i,n}(x)\vdash\tau_{i,n+1}(\Phi(x))\qquad(i\in\{1,2\},\ n\in\Z).
\end{gather*}
So $\Phi$ is a ring automorphism, and by Lemma~\ref{lem:hom} it maps $I_{i,n}$
onto $I_{i,n+1}$ and $K_{i,n}$ onto $K_{i,n+1}$. Homomorphisms of models
commute with $\Phi$. In a separated model, $\Phi$ fixes the idempotent $e$ of
Proposition~\ref{prop:classification}, which does not depend on the index; so
$\Phi$ preserves the two factors $N_1,N_2$, the \emph{leg localizations}
$A_i=N_i$. For a collided model put $A_i=A$. Let
$\sG^{\Phi}=\Set[\mathbb T_{\mathrm{BD}}^{\Phi}]$, with forgetful morphism
$u\colon\sG^{\Phi}\to\sG^{\Z}$. Every native test factors through $u$ via
$\varphi_p$ (shared-prime) or $\varphi_p\times\varphi_q$ (mixed-prime); see
Remark~\ref{rem:native}.

\begin{remark}[Native models]\label{rem:native}
Let $p\neq23$ be a prime and $C^\flat$ an algebraically closed complete
nonarchimedean field of characteristic $p$. Let $\xi_1,\xi_2$ be distinguished
elements of $W(\cO_{C^\flat})$, and let $\nu_i$ be the tails of
\cite[Section~4, Lemma~4.2]{DA26b}, built from compatible $p$-power roots of
unity in the untilt of $\xi_i$, so that $\varphi(\nu_i)=\xi_i\nu_i$. Then
$W(\cO_{C^\flat})$ with $\mu_{i,n}=W^\times\varphi^n(\xi_i)$,
$\tau_{i,n}=W^\times\varphi^n(\nu_i)$ and $\Phi=\varphi_p$ is a collided model
of $\mathbb T^{\Phi}_{\mathrm{BD}}$; this is the shared-prime test. Indeed,
$W(\cO_{C^\flat})$ is a strictly henselian local ring, torsion-free, with
$23$ invertible. The generators are regular \cite[Section~4]{DA26b}, and
$\varphi^{n+1}(\nu_i)=\varphi^n(\xi_i)\varphi^n(\nu_i)$. Each quotient by
$\varphi^n(\xi_i)$ is the ring of integers of an untilt of $C^\flat$, a
valuation ring of an algebraically closed field, so a strictly henselian
local domain. Now apply the converse part of
Proposition~\ref{prop:classification}. The product of two such rings, at
primes $p\neq q$, is a separated model; this is the mixed-prime test. It
carries the marks and tails of leg $i$ on the $i$-th factor and the unit
ideal on the other, and $\Phi=\varphi_p\times\varphi_q$.
\end{remark}

\begin{lemma}[A $\Phi$-model]\label{lem:R-Z}
The shift $\Phi(\iota_{i,n})=\iota_{i,n+1}$, $\Phi(\kappa_{i,n})=\kappa_{i,n+1}$
extends to an automorphism of the collided model $M_0$ of
Example~\ref{ex:tower-model}, making $(M_0,\Phi)$ a model of
$\mathbb T_{\mathrm{BD}}^{\Phi}$.
\end{lemma}

\begin{proof}
The shift preserves the relations $\kappa_{i,n+1}=\iota_{i,n}\kappa_{i,n}$ and
is bijective on generators, so it is an automorphism of $R_{\Z}$ with
$\Phi(Q)=Q$. By Lemma~\ref{lem:sh}(3), the induced local automorphism of
$(R_{\Z})_Q$, and its inverse, extend to local endomorphisms of $M_0$. Their
composites extend the identity of $(R_{\Z})_Q$, so they are automorphisms by
the second half of Lemma~\ref{lem:sh}(3); hence the extension $\Phi$ of the
shift is an automorphism of $M_0$. It maps $M_0^\times\iota_{i,n}$ onto
$M_0^\times\iota_{i,n+1}$ and $M_0^\times\kappa_{i,n}$ onto
$M_0^\times\kappa_{i,n+1}$, as required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C}]
\emph{(1)} For any finite \'etale Galois cover $U\to\Spec(\Z[1/23])$ with
group $G$, on any model $(A,\Phi)$ the automorphism $\Phi$ induces
$\bar\Phi_i\colon A_i/I_{i,0}\xrightarrow{\sim}A_i/I_{i,1}$ on each leg
localization $A_i$. Composing $U(\bar\Phi_i)$ with the inverse of the
henselian common-lift bijection
$D_i\colon U(A_i/I_{i,0})\xleftarrow{\sim}U(A_i)\xrightarrow{\sim}U(A_i/I_{i,1})$
gives a $G$-equivariant automorphism $F_i\in\Aut_G(U(A_i/I_{i,0}))$, whose
conjugacy class in $G$ is locally constant on $\sG^{\Phi}$ and equals
$\Frob_p$ (resp.\ $\Frob_q$) on native $(p,q)$-tests. Surjectivity holds by
Chebotarev. For example, $U=\Spec(\Z[1/23][\sqrt{-23}])$ separates the $p=2$
locus ($F_1=+\id$) from the $p=5$ locus ($F_1=-\id$).

\emph{(2)} By Lemma~\ref{lem:R-Z}, $\sG^{\Phi}$ is nondegenerate. For any
$H\in\FLC(\sG^{\Z})$, the equalizer $E$ of two sections is a complemented
subobject of $1$, since $H$ is decidable. If the sections agree on
$\sG^{\Phi}$, then $u^*E=1\neq0$, so $E\neq0$, and $E=1$ because $\sG^{\Z}$
is connected (Proposition~\ref{prop:connected}). Applying this to
$\mathcal{H}om(H_1,H_2)$ gives faithfulness of $u^*$.
\end{proof}

\begin{remark}[The extraction functor is not established]\label{rem:extraction-gap}
The first version defined $\Extr(\cF)$ by evaluating
$\cF\in\FLC(\sG^{\Phi})$ at the separated model
$M_0^{\sep}=(M_0)_{J^{\mathrm{mt}}_1}^{\sh}\times(M_0)_{J^{\mathrm{mt}}_2}^{\sh}$,
where $J^{\mathrm{mt}}_i$ is generated by the leg-$i$ marks and tails, and claimed an unramified action of
$\Pi^2$. Two steps fail as written. First, the residue field of
$(M_0)_{J^{\mathrm{mt}}_i}^{\sh}$ is the separable closure of
$\overline{\Q}(\iota_{3-i,\bullet},\kappa_{3-i,\bullet})$, so the group acting
on $\cF(M_0^{\sep})$ is the product of the absolute Galois groups of these
transcendental extensions, not $\Gal(\overline{\Q}/\Q)^2$; a restriction to
$\Gal(\overline{\Q}/\Q)^2$ requires a choice of splitting, and the shift
$\Phi$ must be shown compatible with it. Second, the assertion that
$I_p\times I_p$ fixes the cospecialization from the characteristic-$p$
separated model was not proved: one must show that each inertia element
extends to an automorphism of $M_0^{\sep}$ fixing the image of that
cospecialization, which involves the transcendental leg variables as well
as the constants.
\end{remark}

\begin{question}\label{q:extraction}
Is there a functor $\FLC(\sG^{\Phi})\to\Fin_{\mathrm{cont}}(\Pi^2)$, unramified
at every $p\neq 23$, which is a left inverse to pullback of continuous
$\Pi^2$-sets along $\sG^{\Phi}\to\sG^{\Z}$?
\end{question}

Over $\sG^{\Phi}$, one can also define the genuine single-bundle
$\Phi$-shtuka stack $\Sht^{\Phi}_{r,(\mu_1,\mu_2)}\to\sG^{\Phi}$ classifying
rank-$r$ projective $\cA$-modules $\cV$ with $\phi\colon\Phi^*\cV\dashrightarrow\cV$
bounded by $(\mu_1,\mu_2)$ at $(\cI_{1,0},\cI_{2,0})$. Theorem~\ref{thm:D}
shows that, in the tail-free setting, the all-prime Dieudonn\'e family of a
non-CM elliptic curve does not come from a single global $\Phi$-shtuka.

\section{The tail-free Belair--Elkies obstruction (Theorem~\ref{thm:D})}\label{sec:bms}

\emph{Idea.} For a non-CM elliptic curve $E/\Z[1/N]$, supersingularity mod $p$
is a single first-order equation ($\phi_p^2\equiv 0\bmod p$). By Elkies and
Serre, the supersingular primes are infinite of density~$0$, so an
ultraproduct of them has the exact same Chebotarev type as an ultraproduct of
ordinary primes. By Ax and Belair--Macintyre--Scanlon, the two ultraproducts
of Witt rings with Frobenius are elementarily equivalent—contradiction.

Fix $N\ge 2$ and work on the \emph{tail-free} $\Phi$-enriched collision
topos $\sG^{\Phi,\mathrm{nt}}_N=\Set[\mathbb T_{\mathrm{BD}}^{\Phi,\mathrm{nt}}]$
over $\Z[1/N]$. Here $\mathbb T_{\mathrm{BD}}^{\Phi,\mathrm{nt}}$ is the
theory over $\Sigma^{\Z}$ without the symbols $\tau_{i,n}$. Its axioms are
those of Definition~\ref{def:theories} and of Section~\ref{sec:phi} that do
not mention tails, with $23$ replaced by $N$ in (R), and with (Tor$_p$) for
$p\nmid N$. For every prime $p\nmid N$, the structure
\[
  \fW_p \;=\; \bigl(W(\overline{\F}_p),\, \mu_{i,n}=W(\overline{\F}_p)^\times p,\,
  \Phi=\varphi_p\bigr),\qquad I_{i,n}=(p),
\]
is a collided model of $\mathbb T_{\mathrm{BD}}^{\Phi,\mathrm{nt}}$. The ring
$W(\overline{\F}_p)$ is a torsion-free strictly henselian local ring in which
$N$ is invertible, and $p$ is regular. Every mark is the proper ideal $(p)$,
and $W(\overline{\F}_p)/(p)=\overline{\F}_p$ is a field. So the converse part
of Proposition~\ref{prop:classification}, whose proof does not involve
tails, gives (L), (X) and (H), and \textup{(V$'$)} holds. Finally
$\varphi_p(p)=p$. No tails can be adjoined: a regular generator $k_n$ of
$K_{i,n}$ with $K_{i,n+1}=pK_{i,n}$ for all $n\in\Z$ would give
$K_{i,0}=p^mK_{i,-m}\subseteq\bigcap_mp^mW(\overline{\F}_p)=0$.

\begin{proof}[Proof of Theorem~\ref{thm:D}]
Let $E/\Z[1/N]$ be a non-CM elliptic curve, and for each $p\nmid N$ let
$(M_p,\phi_p)=M_\triangle(E[p^\infty])(W(\overline{\F}_p))$ be the
Dieudonn\'e module of $E_{\overline{\F}_p}[p^\infty]$ (a free rank-$2$
$W(\overline{\F}_p)$-module with $\varphi_p$-semilinear
$\phi_p\colon\varphi_p^*M_p\to M_p$ of cokernel $W(\overline{\F}_p)/(p)$).
Over $W(\overline{\F}_p)$:
\begin{itemize}
\item if $E_{\overline{\F}_p}$ is ordinary, $M_p\cong We_1\oplus We_2$ with
  $\phi_p(e_1)=e_1$, $\phi_p(e_2)=pe_2$, so $\phi_p^2(e_1)=e_1\notin pM_p$;
\item if $E_{\overline{\F}_p}$ is supersingular, $M_p\cong We_1\oplus We_2$
  with $\phi_p(e_1)=e_2$, $\phi_p(e_2)=pe_1$, so $\phi_p^2((\varphi_p^2)^*M_p)\subseteq pM_p$.
\end{itemize}
Thus $E_{\overline{\F}_p}$ is supersingular if and only if
$\phi_p^2((\varphi_p^2)^*M_p)\subseteq pM_p$.

Suppose for contradiction that a global rank-$2$ $\Phi$-shtuka
$(\cV,\phi\colon\Phi^*\cV\to\cV)$ exists on $\sG^{\Phi,\mathrm{nt}}_N$
realizing $(M_p,\phi_p)$ at every $\fW_p$ ($p\nmid N$). Because
$\sG^{\Phi,\mathrm{nt}}_N$ is coherent, $\cV$ is trivialized on a finite
coherent cover $\{U_1,\dots,U_m\}$ of $1$, on each of which $\phi$ is a
$2\times 2$ matrix of coherent-definable ring elements. Hence
\[
  \sigma_{\mathrm{ss}} \;:\; \text{``}\phi^2(\Phi^{2*}\cV)\subseteq I_{1,0}\cV\text{''}
\]
is a first-order sentence in the language of
$\mathbb T_{\mathrm{BD}}^{\Phi,\mathrm{nt}}$ satisfying
$\fW_p\models\sigma_{\mathrm{ss}}\iff p\in S_{\mathrm{ss}}(E)$, where
$S_{\mathrm{ss}}(E)$ is the set of supersingular primes of $E$.

Since $E$ is non-CM, $S_{\mathrm{ss}}(E)$ is infinite by Elkies's theorem
\cite{Elk87} and has natural density $0$ by Serre's theorem \cite{Ser81}.
Let $\cU$ be a nonprincipal ultrafilter on $P_N=\{p:p\nmid N\}$ concentrating
on $S_{\mathrm{ss}}(E)$. For every finite Galois extension $L/\Q$, the
Chebotarev set $C_{\cU}(L)\subseteq P_N$ matching the Frobenius class of
$\cU$ in $\Gal(L/\Q)$ has positive density, so every finite intersection of
such sets meets the ordinary primes $P_N\setminus S_{\mathrm{ss}}(E)$ in
infinitely many primes. By compactness, there exists a nonprincipal
ultrafilter $\cU'$ on $P_N$ concentrating on $P_N\setminus S_{\mathrm{ss}}(E)$
with the exact same Chebotarev type as $\cU$.

By Ax's theorem \cite{Ax68}, the ultraproducts $\prod_{\cU}\F_p$ and
$\prod_{\cU'}\F_p$ are elementarily equivalent, hence the residue difference
fields $(\prod_{\cU}\overline{\F}_p,[\varphi_p]_{\cU})$ and
$(\prod_{\cU'}\overline{\F}_p,[\varphi_p]_{\cU'})$ are elementarily
equivalent (both are models of $\mathrm{ACFA}_0$ with the same relative
algebraic closure of $\Q$ fixed by Frobenius). By Belair--Macintyre--Scanlon
\cite[Theorem~7.1, Corollary~7.2]{BMS07}, the first-order theory of
$(W(\overline{\F}_p),\varphi_p)$ in the valued difference ring language is
determined by that of its residue difference field $(\overline{\F}_p,\varphi_p)$;
since $I_{i,n}=(p)$ is definable from $p$, it follows that
\[
  \prod_{\cU}\fW_p \;\equiv\; \prod_{\cU'}\fW_p.
\]
Yet by Łoś's theorem $\prod_{\cU}\fW_p\models\sigma_{\mathrm{ss}}$ while
$\prod_{\cU'}\fW_p\models\neg\sigma_{\mathrm{ss}}$, a contradiction.
\end{proof}

\begin{remark}[Positive contrast: fixed $\ell$]
For any fixed prime $\ell\nmid N$, the finite \'etale group scheme $E[\ell]$
over $\Z[1/N\ell]$ pulls back along the structure map to a finite locally
constant object over the corresponding collision topos over $\Z[1/N\ell]$,
and further to its $\Phi$-enrichment. So a single fixed-$\ell$ torsion
object causes no difficulty. The obstruction in
Theorem~\ref{thm:D} is specifically to unifying the all-prime Frobenius family
$\{M_\triangle(E[p^\infty])\}_{p\nmid N}$ inside a first-order coherent
topos, motivating the move to genuinely geometric/prismatic stacks (such as
the Nygaard--prismatic stack $\mathcal X_N^{\mathcal N,(2)}$).
\end{remark}

\end{document}